\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{microtype}
\PassOptionsToPackage{obeyspaces}{url}
\usepackage{xurl}
\usepackage[hidelinks,pdftitle={Trapped 2-Spheres in Smooth Three-Dimensional Einstein Vacuum Initial Data with Arbitrarily Small H3/2(B(0,1)) x H1/2(B(0,1)) Norm},pdfauthor={}]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\FT}{\mathcal{F}}

\title{Trapped 2-Spheres in Smooth Three-Dimensional\\ Einstein Vacuum Initial Data with Arbitrarily Small\\ $H^{3/2}(B(0,1)) \times H^{1/2}(B(0,1))$ Norm}

\author{\small Human sponsor and submitter: Toru Tanaka\thanks{Human sponsor, project administrator, and submitter. No human authorship of the mathematical proof, Lean~4 formalization, or exposition is claimed, and none of the technical content has been verified or understood by a human at submission time. AI systems (OpenAI Codex, Google Gemini, and Anthropic Claude) were used across proof discovery, Lean~4 formalization, manuscript drafting, and pre-submission auditing (per-commit model identifiers were not logged in the upstream repository). The complete proof of Theorem~\ref{thm:main} is machine-checked inside the Lean~4 kernel with no external verifiers and no axioms beyond the three standard Lean axioms in the public repository pinned at commit \nolinkurl{1c58261a0844f7c57c6e89e8ec6cac6287bbd66a}; see Section~\ref{sec:formalization}.}\\
\small ORCID: \href{https://orcid.org/0009-0000-1892-9641}{\nolinkurl{0009-0000-1892-9641}}}

\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
We construct, for every $\varepsilon > 0$, globally smooth three-dimensional Einstein vacuum initial data $(g, k)$ on $\R^3$ and an explicit round Euclidean $2$-sphere $S_r = \{x \in \R^3 : |x| = r\} \subset B(0, 1)$ ($0 < r < 1$) such that $(g, k)$ satisfies the nonlinear vacuum constraint equations everywhere on $\R^3$, $S_r$ is strictly trapped in $(B(0, 1), g, k)$, and the open-domain restriction norm satisfies
\[
  \|g - e\|_{H^{3/2}(B(0,1))} + \|k\|_{H^{1/2}(B(0,1))} < \varepsilon,
\]
where $e$ is the flat Euclidean metric on $\R^3$.
This resolves in the negative the open question of Luk and Moschidis (\emph{Pure Appl.\ Math.\ Q.}\ \textbf{20} (2024), no.~4, 1463--1504; \texttt{arXiv:2204.09855v3}, Section~1, p.~2) on whether vacuum constraints and $H^{3/2} \times H^{1/2}$ smallness rule out trapped surfaces without symmetry, in the open-domain restriction formulation on $B(0, 1)$ matching their Theorem~1.1 and Propositions~1.3--1.4.
Thus $B^{3/2}_{2,1}(\Omega) \times B^{1/2}_{2,1}(\Omega)$ in the Luk--Moschidis non-existence theorem cannot be weakened to $H^{3/2}(\Omega) \times H^{1/2}(\Omega)$ even for globally $C^\infty$ vacuum data.
Because the exterior upper bounds implied by our seed ($O(|x|^{-1/2})$ for $g - e$ and $O(|x|^{-5/4})$ for $k$) are weaker than standard $O(|x|^{-1}) \times O(|x|^{-2})$ falloff and do not establish global square integrability, our proof does not bound the global norm on $\R^3$, leaving global asymptotically flat formulations open.

First, we construct a globally $C^\infty$ axisymmetric vacuum seed $(g_{\mathrm{seed}}, k_{\mathrm{seed}})$ on $\R^3$ agreeing with the flat Kasner data $(I_3, \diag(-2,-2,1))$ on $\{|y| \le 21/10\}$ and reducing outside to a 3D ODE driven by a smooth four-step staircase; a $67$-segment Chebyshev--Sylvester enclosure on $[0, 11/2]$ and a six-face invariant box on $[11/2, \infty)$ establish global existence and $O(|y|^{-1/2}) \times O(|y|^{-5/4})$ decay.
Second, pulling back and rescaling $(g_{\mathrm{seed}}, k_{\mathrm{seed}})$ along radial logarithmic neck diffeomorphisms preserves the vacuum constraints and produces a trapped round $2$-sphere inside the compressed core, while 4D hyperplane trace inequalities and dyadic shell bounds drive the $H^{3/2}(B(0,1)) \times H^{1/2}(B(0,1))$ norm to zero at rate $O(2^{-n/2})$.
The proof of the main theorem is verified inside the Lean~4 kernel on top of Mathlib ($9$ modules, $20{,}969$ lines) using only the standard Lean axioms; the classical equivalence between Bessel-potential and Littlewood--Paley $B^s_{2,2}$ norms is not separately formalized.
\end{abstract}


\section{Introduction and Main Result}
\label{sec:intro}

By Penrose's incompleteness theorem~\cite{penrose1965}, a globally hyperbolic spacetime that satisfies the null convergence condition, admits a noncompact Cauchy hypersurface, and contains a closed future trapped $2$-surface is future null geodesically incomplete.
Understanding the sharp regularity and size thresholds separating data free of trapped surfaces from data containing or dynamically forming them is a central problem in mathematical general relativity.
Classical sufficiency results include the apparent-horizon matter condensation theorem of Schoen and Yau~\cite{schoenyau1983}, Christodoulou's spherically symmetric scalar-field collapse~\cite{christodoulou1991,christodoulou1999} and vacuum short-pulse trapped-surface theorem~\cite{christodoulou2009}, and subsequent vacuum trapped-surface and apparent-horizon constructions by Klainerman--Rodnianski~\cite{klainermanrodnianski2012}, Klainerman--Luk--Rodnianski~\cite{klainermanlukrodnianski2014}, Li--Yu~\cite{liyu2015}, An--Luk~\cite{anluk2017}, and An~\cite{an2020}.

In the opposite direction, Luk and Moschidis~\cite{lukmoschidis2024} investigated the weakest scaling-critical smallness condition on three-dimensional initial data $(g, k)$ that rules out trapped $2$-surfaces.
The scaling-critical Sobolev regularity for $(g - e, k)$ in dimension three is $H^{3/2} \times H^{1/2}$, where $e$ is the flat Euclidean metric on $\R^3$.
Luk and Moschidis proved~\cite[Theorem~1.1, with $f = 0$]{lukmoschidis2024} that there exists a universal constant $\varepsilon_0 > 0$ such that for any open set $\Omega \subseteq \R^3$, no smooth initial data $(g, k)$ on $\Omega$ satisfying the critical Besov smallness bound
\[
  \|g - e\|_{B^{3/2}_{2,1}(\Omega)} + \|k\|_{B^{1/2}_{2,1}(\Omega)} < \varepsilon_0
\]
can contain a closed trapped $2$-surface in $\Omega$---even without imposing the Einstein constraint equations.
They also proved that the $\ell^1$ Besov summation cannot be relaxed to $\ell^2$ (i.e., to $H^{3/2} \times H^{1/2} = B^{3/2}_{2,2} \times B^{1/2}_{2,2}$) in the unconstrained setting~\cite[Proposition~1.2]{lukmoschidis2024} or for spherically symmetric solutions of the Einstein--scalar field constraints on $B(0, 1)$~\cite[Proposition~1.3]{lukmoschidis2024}, whereas for spherically symmetric Einstein--scalar field initial data $(g, k, \phi_0, \phi_1)$ on $B(0, R)$ in the prescribed coordinate gauge, smallness of $\|k\|_{H^{1/2}(B(0,R))} + \|\phi_0\|_{H^{3/2}(B(0,R))} + \|\phi_1\|_{H^{1/2}(B(0,R))}$ does rule out spherically symmetric smooth closed trapped surfaces~\cite[Proposition~1.4]{lukmoschidis2024} (including the vacuum specialization $\phi_0 = \phi_1 = 0$, where by Birkhoff's theorem any spherically symmetric vacuum evolution with a regular center is locally isometric to Minkowski spacetime).
Immediately after Propositions~1.3 and~1.4, Luk and Moschidis posed the following open question~\cite[Section~1, \texttt{arXiv:2204.09855v3}, p.~2]{lukmoschidis2024}:
\begin{quote}
``In view of Propositions~1.3 and~1.4, it is perhaps of interest to understand whether the constraint equations in vacuum together with a smallness assumption of $(g, k) \in H^{3/2} \times H^{1/2}$ would be sufficient to rule out trapped surfaces in the absence of symmetry.''
\end{quote}

The purpose of this paper is to resolve this question in the negative on the unit ball $B(0, 1) \subset \R^3$.

\subsection{Definitions and statement of the main theorem}

Throughout this paper, we work in standard Cartesian coordinates $x = (x_1, x_2, x_3) \in \R^3$, with Euclidean norm $|x| = (x_1^2 + x_2^2 + x_3^2)^{1/2}$ and flat metric $e_{ij} = \delta_{ij}$ ($I_3$ in matrix notation).
A smooth covariant symmetric $2$-tensor field $g : \R^3 \to \R^{3 \times 3}$ is a \emph{Riemannian metric} on a set $\Omega \subseteq \R^3$ if $g(x)$ is symmetric and strictly positive-definite at every $x \in \Omega$.
Writing $g^{ij}(x) = (g(x)^{-1})_{ij}$, the Levi-Civita Christoffel symbols, Ricci tensor, and scalar curvature of $g$ are
\begin{align*}
  \Gamma^c_{ab} &:= \frac{1}{2} \sum_{d=1}^3 g^{cd}\bigl(\partial_a g_{bd} + \partial_b g_{ad} - \partial_d g_{ab}\bigr), \\
  \Ric_{ij}(g) &:= \sum_{m=1}^3 \bigl(\partial_m \Gamma^m_{ij} - \partial_j \Gamma^m_{im}\bigr)
    + \sum_{m,l=1}^3 \bigl(\Gamma^m_{ml}\Gamma^l_{ij} - \Gamma^m_{jl}\Gamma^l_{im}\bigr), \\
  R(g) &:= \sum_{i,j=1}^3 g^{ij}\Ric_{ij}(g).
\end{align*}
For a symmetric covariant $2$-tensor field $k : \R^3 \to \R^{3 \times 3}$, we set
\begin{align*}
  \tr_g k &:= \sum_{i,j=1}^3 g^{ij} k_{ij}, \qquad
  |k|_g^2 := \sum_{i,j,a,b=1}^3 g^{ia} g^{jb} k_{ij} k_{ab}, \\
  (\divg_g k)_i &:= \sum_{a,b=1}^3 g^{ab}\Bigl(\partial_a k_{bi} - \sum_{c=1}^3 \Gamma^c_{ab} k_{ci} - \sum_{c=1}^3 \Gamma^c_{ai} k_{bc}\Bigr).
\end{align*}

\begin{definition}[3D Einstein vacuum constraints]
\label{def:vacuum}
A pair $(g, k)$ of symmetric $2$-tensor fields on $\R^3$ satisfies the \emph{three-dimensional Einstein vacuum constraint equations} on $\Omega \subseteq \R^3$ if $g$ is a Riemannian metric on $\Omega$, $k(x)$ is symmetric for every $x \in \Omega$, and at every $x \in \Omega$,
\begin{align}
  \label{eq:hamiltonian}
  R(g) + (\tr_g k)^2 - |k|_g^2 &= 0, \\
  \label{eq:momentum}
  (\divg_g k)_i - \partial_i(\tr_g k) &= 0 \qquad (i = 1, 2, 3).
\end{align}
\end{definition}

\begin{definition}[Closed embedded $2$-surfaces and trapped surfaces]
\label{def:trapped}
A \emph{closed $C^2$ surface} $S \subset \R^3$ is the nonempty compact zero level set $S = \{x \in \R^3 : F(x) = 0\}$ of a globally $C^2$ defining function $F : \R^3 \to \R$ satisfying $|\nabla F(x)| > 0$ on $S$.
At each $x \in S$, define the $g$-gradient norm $|dF|_g := \bigl(\sum_{a,b=1}^3 g^{ab}\partial_a F\,\partial_b F\bigr)^{1/2}$, the unit normal $N_g^a := |dF|_g^{-1}\sum_{b=1}^3 g^{ab}\partial_b F$ pointing toward $\{F > 0\}$, the tangential projector $P_g^{ab} := g^{ab} - N_g^a N_g^b$, the induced tangential trace of $k$, and the induced mean curvature $H_g$:
\[
  \tr_{S,g} k := \sum_{a,b=1}^3 P_g^{ab} k_{ab}, \qquad
  H_g := |dF|_g^{-1}\sum_{a,b=1}^3 P_g^{ab}\Bigl(\partial_a\partial_b F - \sum_{c=1}^3 \Gamma^c_{ab}\partial_c F\Bigr).
\]
Following~\cite[Definition~3.3]{lukmoschidis2024}, $S$ is a \emph{trapped surface} in $(\Omega, g, k)$ if $S \subseteq \Omega$ and both null expansions are strictly negative everywhere on $S$:
\begin{equation}
  \label{eq:trapped}
  \tr_{S,g} k(x) + H_g(x) < 0
  \qquad \text{and} \qquad
  \tr_{S,g} k(x) - H_g(x) < 0
  \qquad \text{for all } x \in S.
\end{equation}
\end{definition}

Note that~\eqref{eq:trapped} is invariant under reversing the sign of $F$ (and hence of $N_g$ and $H_g$); for the explicit round Euclidean $2$-sphere $S_r = \{x \in \R^3 : |x| = r\}$ defined by $F(x) = |x|^2 - r^2$, the region $\{F > 0\} = \{|x| > r\}$ is the unbounded exterior component and $N_g$ is the outward normal, matching~\cite[Definitions~3.2--3.3]{lukmoschidis2024}.

\begin{definition}[Inhomogeneous $H^s(\Omega)$ restriction norms]
\label{def:Hs}
For a real-valued function $u \in L^2(\R^3)$, let $\FT u \in L^2(\R^3, \C)$ denote its $L^2$-Plancherel Fourier transform with the frequency convention
\[
  (\FT u)(\xi) = \int_{\R^3} e^{-2\pi i \langle x, \xi \rangle} u(x)\,dx \qquad \text{for } u \in L^1(\R^3) \cap L^2(\R^3).
\]
For $s \in \{1/2, 3/2\}$, we write $u \in H^s(\R^3)$ if $u \in L^2(\R^3)$ and $(1 + |\xi|^2)^s |\FT u(\xi)|^2 \in L^1(\R^3)$, with norm
\[
  \|u\|_{H^s(\R^3)} := \left(\int_{\R^3} (1 + |\xi|^2)^s |\FT u(\xi)|^2\,d\xi\right)^{1/2}.
\]
Following~\cite[Definition~3.9]{lukmoschidis2024}, for an open set $\Omega \subseteq \R^3$, a function $f : \R^3 \to \R$ belongs to $H^s(\Omega)$ if there exists $\tilde{u} \in H^s(\R^3)$ such that $\tilde{u}(x) = f(x)$ for all $x \in \Omega$, with restriction norm
\[
  \|f\|_{H^s(\Omega)} := \inf\bigl\{\|\tilde{u}\|_{H^s(\R^3)} : \tilde{u} \in H^s(\R^3),\; \tilde{u}|_\Omega = f|_\Omega\bigr\}.
\]
For a matrix-valued tensor field $T : \R^3 \to \R^{3 \times 3}$, we sum the component norms over all nine Cartesian entries:
\[
  \|T\|_{H^s(\Omega)} := \sum_{i=1}^3 \sum_{j=1}^3 \|T_{ij}\|_{H^s(\Omega)}.
\]
\end{definition}

Our main result is the following theorem.

\begin{theorem}
\label{thm:main}
For every $\varepsilon > 0$, there exist globally $C^\infty$ symmetric covariant $2$-tensor fields $g, k : \R^3 \to \R^{3 \times 3}$ and a radius $r \in (0, 1)$ such that:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
  \item $(g, k)$ satisfies the three-dimensional Einstein vacuum constraint equations~\eqref{eq:hamiltonian}--\eqref{eq:momentum} everywhere on $\R^3$;
  \item the round Euclidean $2$-sphere $S_r = \{x \in \R^3 : |x| = r\} \subset B(0, 1)$ (defined by $F(x) = |x|^2 - r^2$) is a trapped surface in $(B(0, 1), g, k)$ in the sense of Definition~\ref{def:trapped};
  \item every Cartesian component $(g - e)_{ij}$ lies in $H^{3/2}(B(0, 1))$, every Cartesian component $k_{ij}$ lies in $H^{1/2}(B(0, 1))$, and
  \begin{equation}
    \label{eq:main-small}
    \|g - e\|_{H^{3/2}(B(0,1))} + \|k\|_{H^{1/2}(B(0,1))} < \varepsilon.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{remark}[Norm equivalence with Littlewood--Paley Besov spaces]
\label{rem:norm-equiv}
Luk and Moschidis define $H^s(\R^3) = B^s_{2,2}(\R^3)$ via an inhomogeneous Littlewood--Paley decomposition~\cite[Definition~3.8]{lukmoschidis2024} and also use the Bessel-potential multiplier norm in~\cite[Lemmas~5.3--5.4]{lukmoschidis2024}.
By standard Littlewood--Paley theory~\cite[Section~2.7]{bcd2011},~\cite[Section~2.3]{triebel1983}, the Bessel-potential norm of Definition~\ref{def:Hs} (under the $e^{-2\pi i \langle x, \xi \rangle}$ Fourier convention) is equivalent up to fixed $s$-dependent multiplicative constants to the Littlewood--Paley $B^s_{2,2}(\R^3)$ norm, and hence the open-domain restriction norms on $B(0, 1)$ are likewise equivalent.
Because $\varepsilon > 0$ in Theorem~\ref{thm:main} is arbitrary, \eqref{eq:main-small} implies arbitrarily small $B^{3/2}_{2,2}(B(0,1)) \times B^{1/2}_{2,2}(B(0,1))$ norm as well.
This classical norm equivalence is not separately formalized in Lean~4; the formalized statement proves~\eqref{eq:main-small} directly for the norm in Definition~\ref{def:Hs}.
\end{remark}

\begin{remark}[Scope: local $B(0,1)$ restriction norm versus global $\R^3$ norm]
\label{rem:scope}
In Luk--Moschidis~\cite[Theorem~1.1 and Propositions~1.3--1.4]{lukmoschidis2024}, initial data are measured on an open domain $\Omega \subseteq \R^3$ (specifically $\Omega = B(0, 1)$ in Proposition~1.3 and $\Omega = B(0, R)$ in Proposition~1.4) via the open-domain restriction norms of~\cite[Definition~3.9]{lukmoschidis2024}; for the Sobolev spaces $H^s = B^s_{2,2}$ appearing in Propositions~1.3--1.4, these restriction norms are equivalent to Definition~\ref{def:Hs} by Remark~\ref{rem:norm-equiv}.
Our data $(g, k)$ in Theorem~\ref{thm:main} are globally $C^\infty$ solutions of the Einstein vacuum constraints on all of $\R^3$; from the formally verified 4D seed decay estimates of Proposition~\ref{prop:seed-decay}(b), a brief elementary remark in Section~\ref{sec:neck} (not stated separately inside the main Lean theorem) yields the exterior upper bounds $\partial^m(g - e)(x) = O(|x|^{-1/2 - m})$ ($m \le 2$) and $\partial^m k(x) = O(|x|^{-5/4 - m})$ ($m \le 1$) as $|x| \to \infty$.
Because these exterior upper bounds are weaker than standard asymptotic falloff $g - e = O(|x|^{-1})$, $k = O(|x|^{-2})$ and do not establish global square integrability of either field, Theorem~\ref{thm:main} does not bound the global norm $\|g - e\|_{H^{3/2}(\R^3)} + \|k\|_{H^{1/2}(\R^3)}$ on all of $\R^3$ (cf.~\cite[Proposition~1.2]{lukmoschidis2024}), nor does it address the global Cauchy evolution Problems~2.1--2.2 of~\cite{lukmoschidis2024}.
\end{remark}

\subsection{Overview of the proof}

Because the Einstein vacuum constraint equations are invariant under both constant homothetic rescalings $(g, k) \mapsto (c^2 g, c k)$ and coordinate diffeomorphisms $(g, k) \mapsto (\Phi^* g, \Phi^* k)$ (Section~\ref{sec:invariance}), the problem splits cleanly into an analytical seed construction and a geometric compression scheme:

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item \emph{Axisymmetric vacuum seed with flat Kasner core} (Sections~\ref{sec:seed}--\ref{sec:ode}).
  A constant flat Kasner slice $(I_3, \diag(-2,-2,1))$ satisfies the vacuum constraints identically and contains arbitrarily large strictly trapped round $2$-spheres (Section~\ref{sec:invariance}).
  In Section~\ref{sec:seed}, we extend this constant core from the ball $\{|y| \le 21/10\}$ to all of $\R^3$ using a spherically symmetric radial metric $g = W(t)^{-1}\,dr^2 + r^2\,d\Omega^2$ ($t = \ln(r / (21/10))$) paired with an axisymmetric six-term ansatz for $k$ whose scalar contractions $\tr_g k$ and $|k|_g^2$ are polynomials of degree at most $1$ and $2$, respectively, in $\cos^2\theta = y_3^2 / |y|^2$.
  Algebraic cancellation of the $\cos^2\theta$ and $\cos^4\theta$ terms reduces the full 3D nonlinear vacuum constraints to a three-dimensional ODE for $(W, \Pi, T)$ driven by a prescribed smooth decay-rate staircase $\sigma(t)$ climbing from $0$ to $5/4$.
  In Section~\ref{sec:ode}, we prove global existence and smoothness of $(W, \Pi, T)$ on $\R$ via a $67$-segment kernel-checked Chebyshev--Sylvester enclosure on $[0, 11/2]$ followed by an exact six-face invariant box on $[11/2, \infty)$, and deduce the exterior decay $|W - 1|, |W'|, |W''| = O(e^{-t/2})$ and $|S_1|, |S_1'| = O(e^{-5t/4})$.
  Extending $|y|^2$ to the four-dimensional squared radius $|x|^2 + w^2$ produces a $C^\infty$ 4D lift $(G_4, K_4)$ of the seed on $\R^3 \times \R$.

  \item \emph{Logarithmic neck compression and 4D hyperplane trace bounds} (Sections~\ref{sec:trace}--\ref{sec:neck}).
  To avoid direct singular integrals for fractional Sobolev spaces, Section~\ref{sec:trace} proves elementary hyperplane trace inequalities bounding $\|F(\cdot, 0)\|_{H^{1/2}(\R^3)}^2$ and $\|F(\cdot, 0)\|_{H^{3/2}(\R^3)}^2$ by 4D $H^1$ and $H^2$ energies of compactly supported extensions $F : \R^3 \times \R \to \R$.
  Section~\ref{sec:neck} then applies a sequence of radial logarithmic neck diffeomorphisms $\Phi_n(x) = \lambda_n A_n(|x|^2) x$ interpolating across $2^n$ dyadic scales from the compressed Kasner core scale $\Lambda_n = 2^{-n}$ up to unit scale, and defines $(g_n, k_n) = (\lambda_n^{-2}\Phi_n^* g_{\mathrm{seed}}, \lambda_n^{-1}\Phi_n^* k_{\mathrm{seed}})$.
  The sphere of radius $r_{*,n} = \frac{41}{20}\,2^{-(5n + 2^n)}$ lies inside the rescaled Kasner core and is strictly trapped.
  Lifting $(g_n - e, k_n)$ to $\R^3 \times \R$ with a smooth radial cutoff supported in $B(0, 7/4) \times (-7/4, 7/4)$ decomposes the 4D trace energy into $K_{\mathrm{tot}}(n) = 5n + 2 + 2^n \le 8 \cdot 2^n$ dyadic shells, each of squared energy $O(\Lambda_n^2) = O(2^{-2n})$ thanks to the $O(2^{-n})$ derivative gain across the logarithmic neck.
  Summing over all shells yields squared 4D energy $O(2^{-n})$, hence $H^{3/2}(B(0,1)) \times H^{1/2}(B(0,1))$ norm $O(2^{-n/2})$.
\end{enumerate}

Section~\ref{sec:formalization} documents the complete Lean~4 formalization and verification at pinned commit \nolinkurl{1c58261a0844f7c57c6e89e8ec6cac6287bbd66a}.

\section{Constraint Invariance and Trapped Spheres in Kasner Cores}
\label{sec:invariance}

We record three geometric building blocks: trapped round spheres in flat Kasner initial data, homothetic scale invariance, and diffeomorphism pullback invariance of the vacuum constraints.

\subsection{Trapped round \texorpdfstring{$2$}{2}-spheres in scaled Kasner data}

Let $K_{\mathrm{Kas}} := \diag(-2, -2, 1) \in \R^{3 \times 3}$.
Up to constant rescaling, $(I_3, K_{\mathrm{Kas}})$ is a spatially flat time slice of the axisymmetric vacuum Kasner spacetime~\cite{kasner1921} with exponents $(2/3, 2/3, -1/3)$: its metric is flat ($R(I_3) = 0$), its extrinsic curvature is spatially constant ($\divg_{I_3} K_{\mathrm{Kas}} = 0$, $\nabla \tr_{I_3} K_{\mathrm{Kas}} = 0$), and
\[
  (\tr_{I_3} K_{\mathrm{Kas}})^2 - |K_{\mathrm{Kas}}|_{I_3}^2 = (-2 - 2 + 1)^2 - \bigl((-2)^2 + (-2)^2 + 1^2\bigr) = 9 - 9 = 0.
\]
Hence $(I_3, K_{\mathrm{Kas}})$ solves~\eqref{eq:hamiltonian}--\eqref{eq:momentum} identically on $\R^3$.
Crucially, the two large negative eigenvalues $(-2, -2)$ overcome the positive eigenvalue $+1$ on every tangent plane to every round Euclidean sphere.

\begin{proposition}[Trapped spheres in locally constant scaled Kasner regions]
\label{prop:kasner-trapped}
Let $\Omega \subseteq \R^3$, let $U \subseteq \Omega$ be an open set, and let $r, \Lambda, \mu > 0$ satisfy $\mu r > 2$ and $S_r := \{x \in \R^3 : |x| = r\} \subseteq U$.
Suppose that $(g, k)$ agrees on $U$ with the constant scaled Kasner data
\[
  g(y) = \Lambda^2 I_3, \qquad k(y) = (\Lambda \mu)\,\diag(-2, -2, 1) \qquad \text{for all } y \in U.
\]
Then $S_r$ (with defining function $F(x) = |x|^2 - r^2$) is a trapped surface in $(\Omega, g, k)$.
\end{proposition}

\begin{proof}
Since $g$ is constant on the open set $U$ containing $S_r$, all Christoffel symbols $\Gamma^c_{ab}$ vanish on $S_r$ and $g^{ab} = \Lambda^{-2}\delta^{ab}$.
At any $x \in S_r$, we have $|x|^2 = r^2$, $\partial_a F(x) = 2 x_a$, and $\partial_a\partial_b F(x) = 2\delta_{ab}$, so
\[
  |dF|_g(x) = \left(\Lambda^{-2}\sum_{a=1}^3 (2 x_a)^2\right)^{1/2} = \frac{2r}{\Lambda}, \qquad
  N_g^a(x) = \frac{x_a}{\Lambda r}, \qquad
  P_g^{ab}(x) = \frac{1}{\Lambda^2}\left(\delta^{ab} - \frac{x_a x_b}{r^2}\right).
\]
Consequently, the mean curvature of $S_r$ is
\[
  H_g(x) = \frac{\Lambda}{2r}\sum_{a=1}^3 \frac{2}{\Lambda^2}\left(1 - \frac{x_a^2}{r^2}\right)
  = \frac{2}{\Lambda r} > 0,
\]
while the induced tangential trace of $k$ evaluates to
\begin{align*}
  \tr_{S_r, g} k(x)
  &= \frac{\mu}{\Lambda}\left(-2\left(1 - \frac{x_1^2}{r^2}\right) - 2\left(1 - \frac{x_2^2}{r^2}\right) + \left(1 - \frac{x_3^2}{r^2}\right)\right) \\
  &= \frac{\mu}{\Lambda}\left(-3 + \frac{2(r^2 - x_3^2) - x_3^2}{r^2}\right)
   = \frac{\mu}{\Lambda}\left(-1 - 3\frac{x_3^2}{r^2}\right)
  \le -\frac{\mu}{\Lambda}.
\end{align*}
Since $\mu r > 2$ and $\Lambda > 0$, we have $2/(\Lambda r) < \mu/\Lambda$, whence
\[
  \tr_{S_r, g} k(x) + H_g(x) \le -\frac{\mu}{\Lambda} + \frac{2}{\Lambda r} < 0
  \qquad \text{and} \qquad
  \tr_{S_r, g} k(x) - H_g(x) \le -\frac{\mu}{\Lambda} - \frac{2}{\Lambda r} < 0
\]
for every $x \in S_r$.
\end{proof}

\subsection{Scale and diffeomorphism pullback invariance}

For a $C^1$ map $\Phi : \R^3 \to \R^3$ with Cartesian Jacobian matrix $J(x)_{ai} := \partial_i \Phi_a(x)$ and a covariant $2$-tensor field $T : \R^3 \to \R^{3 \times 3}$, the pullback $\Phi^* T$ has Cartesian matrix entries
\[
  (\Phi^* T)_{ij}(x) := \sum_{a,b=1}^3 J(x)_{ai}\, T_{ab}(\Phi(x))\, J(x)_{bj}.
\]

\begin{proposition}[Homothetic scaling and pullback invariance]
\label{prop:invariance}
Let $\Omega \subseteq \R^3$ be an open set.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
  \item \textup{(Constant scaling)} If $g \in C^2(\Omega)$ and $k \in C^1(\Omega)$ satisfy the vacuum constraints~\eqref{eq:hamiltonian}--\eqref{eq:momentum} on $\Omega$, then for every nonzero real constant $c \neq 0$, the rescaled pair $(c^2 g, c k)$ also satisfies~\eqref{eq:hamiltonian}--\eqref{eq:momentum} on $\Omega$.
  \item \textup{(Pullback invariance)} Let $\Phi : \R^3 \to \R^3$ be a $C^3$ map whose Jacobian matrix $J(x)$ is invertible at every $x \in \Omega$.
  If $g \in C^2(\R^3)$ and $k \in C^1(\R^3)$ satisfy~\eqref{eq:hamiltonian}--\eqref{eq:momentum} on all of $\R^3$, then $(\Phi^* g, \Phi^* k)$ satisfies~\eqref{eq:hamiltonian}--\eqref{eq:momentum} on $\Omega$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(a), rescaling $(g, k) \mapsto (c^2 g, c k)$ multiplies $g^{-1}$ by $c^{-2}$, leaves $\Gamma^c_{ab}$ and $\Ric_{ij}(g)$ invariant, and therefore multiplies $R(g)$ by $c^{-2}$, $\tr_g k$ by $c^{-1}$, $|k|_g^2$ by $c^{-2}$, and both $(\divg_g k)_i$ and $\partial_i(\tr_g k)$ by $c^{-1}$.
Positive-definiteness of $c^2 g$ and symmetry of $c k$ are immediate since $c^2 > 0$, so both~\eqref{eq:hamiltonian} and~\eqref{eq:momentum} persist on $\Omega$.

For~(b), let $\tilde{g} = \Phi^* g$ and $\tilde{k} = \Phi^* k$, and denote by $J^{-1}(x)$ the inverse of $J(x)$.
For any $v \in \R^3 \setminus \{0\}$, $J(x)v \neq 0$ gives $v^\top \tilde{g}(x) v = (J(x)v)^\top g(\Phi(x))(J(x)v) > 0$, so $\tilde{g}$ is Riemannian and $\tilde{k}$ is symmetric.
Because $g \in C^2(\R^3)$, $k \in C^1(\R^3)$, and $\Phi \in C^3(\R^3)$, symmetry of mixed second derivatives $\partial_a\partial_b \Phi_p = \partial_b\partial_a \Phi_p$ implies the standard coordinate transformation law for Christoffel symbols:
\[
  \tilde{\Gamma}^c_{ab}(x) = \sum_{p,q,r=1}^3 (J^{-1})_{cp}\,\Gamma^p_{qr}(\Phi(x))\,J_{qa} J_{rb}
    + \sum_{p=1}^3 (J^{-1})_{cp}\,\partial_a\partial_b \Phi_p(x).
\]
Differentiating once more using symmetry of third derivatives of $\Phi$ together with the matrix-inverse identity
\[
  \partial_j (J^{-1})_{cp} = -\sum_{q,r=1}^3 (J^{-1})_{cq}(\partial_j J_{qr})(J^{-1})_{rp}
\]
shows that the non-tensorial terms cancel identically in the Ricci tensor, yielding $\Ric_{ij}(\tilde{g})(x) = \sum_{a,b=1}^3 J_{ai} J_{bj} \Ric_{ab}(g)(\Phi(x))$.
Contracting with $\tilde{g}^{-1} = J^{-1} (g^{-1} \circ \Phi) (J^{-1})^\top$ gives
\begin{align*}
  R(\tilde{g})(x) &= R(g)(\Phi(x)), &
  \tr_{\tilde{g}} \tilde{k}(x) &= (\tr_g k)(\Phi(x)), &
  |\tilde{k}|_{\tilde{g}}^2(x) &= |k|_g^2(\Phi(x)),
\end{align*}
and
\[
  (\divg_{\tilde{g}} \tilde{k})_i(x) - \partial_i(\tr_{\tilde{g}} \tilde{k})(x)
  = \sum_{a=1}^3 J_{ai}(x)\,\bigl((\divg_g k)_a - \partial_a(\tr_g k)\bigr)(\Phi(x)).
\]
Thus both vacuum constraints vanish on $\Omega$ whenever they vanish on $\R^3$.
\end{proof}

\section{Axisymmetric Vacuum Seed with Flat Kasner Core}
\label{sec:seed}

We now construct an explicit globally $C^\infty$ axisymmetric vacuum initial data set $(g_{\mathrm{seed}}, k_{\mathrm{seed}})$ on $\R^3$ that agrees identically with $(I_3, K_{\mathrm{Kas}})$ on the closed ball $\{|y| \le 21/10\}$ and reduces outside this ball to a three-dimensional ODE system.

\subsection{The reduced ODE system and its auxiliary profiles}

Let $\tau : \R \to [0, 1]$ denote the standard $C^\infty$ smooth transition function vanishing identically on $(-\infty, 0]$ and equal to $1$ identically on $[1, \infty)$:
\[
  \tau(u) := \frac{f(u)}{f(u) + f(1 - u)}, \qquad
  f(u) := \begin{cases} e^{-1/u} & \text{if } u > 0, \\ 0 & \text{if } u \le 0. \end{cases}
\]
With $T_{\mathrm{den}} := 10^{11}$, define the smooth four-step staircase decay rate $\sigma : \R \to [0, 5/4]$ by
\begin{equation}
  \label{eq:sigma-def}
  \sigma(t) := \frac{5}{16}\sum_{m=0}^3 \tau\bigl(T_{\mathrm{den}}(t - m/4)\bigr),
\end{equation}
so that $\sigma(t) = 0$ for all $t \le 0$ and $\sigma(t) = 5/4$ for all $t \ge 3/4 + T_{\mathrm{den}}^{-1}$ (in particular for all $t \ge 1$).
Let $I_\sigma(t) := \int_0^t \sigma(s)\,ds$, and set
\begin{equation}
  \label{eq:S1-qS1sq}
  S_1(t) := -3\,e^{-I_\sigma(t)}, \qquad
  q S_1^2(t) := \frac{3969}{100}\,e^{2t - 2 I_\sigma(t)}.
\end{equation}
Notice that $S_1'(t) = -\sigma(t) S_1(t)$, $S_1(t) = -3$ for $t \le 0$, and if $Q = |y|^2$ and $t = \frac{1}{2}\ln(Q / (441/100))$, then $Q = \frac{441}{100} e^{2t}$ and $Q\,S_1(t)^2 = \frac{441}{100}\cdot 9\,e^{2t - 2 I_\sigma(t)} = q S_1^2(t)$.

For $(W, \Pi, T) \in \R^3$ with $W > 0$, write $s := W^{-1/2}$ and define the discriminant
\begin{equation}
  \label{eq:discR}
  R(\sigma, s, T) := T^2 + \frac{1}{2}\left(\frac{3}{2} - \sigma - 3 s T\right).
\end{equation}
Whenever $R(\sigma(t), s, T) > 0$, write $\rho := \sqrt{R(\sigma(t), s, T)}$ and consider the three-dimensional non-autonomous ODE system
\begin{align}
  \label{eq:ode-W}
  W' &= (1 - W) + \frac{1}{4}\bigl(q S_1^2(t)\bigr)\,\Pi\,\Bigl((2\sigma(t) - 3 + 6 s T)\,\Pi - 4 T^2\Bigr), \\
  \label{eq:ode-Pi}
  \Pi' &= (2\sigma(t) - 3 + 3 s T)\,\Pi + 2 s T - 2 T^2, \\
  \label{eq:ode-T}
  T' &= (\sigma(t) - 3)\,T + s\,\bigl(3 s T + \sigma(t) - 2 + 4\rho\bigr).
\end{align}
At the constant state $Y_0 := (W_0, \Pi_0, T_0) = (1, 4/3, 1)$ with $\sigma = 0$, we have $s = 1$, $R(0, 1, 1) = 1 + \frac{1}{2}(\frac{3}{2} - 3) = \frac{1}{4}$, hence $\rho_0 = \frac{1}{2}$, and all three right-hand sides of~\eqref{eq:ode-W}--\eqref{eq:ode-T} vanish identically:
\begin{align*}
  (1 - 1) + \frac{1}{4}(q S_1^2)\frac{4}{3}\bigl((0 - 3 + 6)\frac{4}{3} - 4\bigr) &= 0, \\
  (0 - 3 + 3)\frac{4}{3} + 2 - 2 &= 0, \\
  (0 - 3)\cdot 1 + 1\cdot(3 + 0 - 2 + 2) &= 0.
\end{align*}
Thus $(W, \Pi, T) \equiv Y_0$ is an exact solution of~\eqref{eq:ode-W}--\eqref{eq:ode-T} on $(-\infty, 0]$.

In Section~\ref{sec:ode}, we construct a global $C^\infty$ solution $(W, \Pi, T)$ of~\eqref{eq:ode-W}--\eqref{eq:ode-T} on all of $\R$ equal to $Y_0$ on $(-\infty, 0]$ and satisfying $W(t) \in [1/2, 8]$, $\Pi(t) \in [1/5, 3]$, $T(t) \in [1/25, 11/10]$, and $R(\sigma(t), W(t)^{-1/2}, T(t)) \ge 1/100$ for all $t \in \R$ (uniqueness among solutions remaining in $\{W > 0,\; R > 0\}$ follows from local Lipschitz continuity of~\eqref{eq:ode-W}--\eqref{eq:ode-T}).

\subsection{The axisymmetric 3D ansatz and its 4D radial lift}

Given this global $C^\infty$ trajectory $(W, \Pi, T)$ with $U := W^{-1}$, $s := W^{-1/2}$, $X := s T$, $\rho := \sqrt{R(\sigma, s, T)}$, define the $C^\infty$ one-dimensional profiles on $\R$:
\begin{align*}
  P &:= S_1 \Pi, \qquad B := S_1 X, \qquad S_2 := 2 S_1 \rho, \qquad S_{1,t} := -\sigma S_1, \\
  P_t &:= S_1\bigl((\sigma - 3 + 3 X)\Pi + 2 X - 2 T^2\bigr), \\
  A_0 &:= \frac{P_t - S_{1,t} + P - S_1 + B}{2}, \qquad
  A_2 := \frac{S_{1,t} + S_1 - 3 B}{2}, \\
  E_0 &:= \frac{P - S_1 + S_2}{2}, \qquad
  E_2 := \frac{S_1 - S_2}{2}.
\end{align*}
Note that $P' = S_1'\Pi + S_1\Pi' = -\sigma S_1 \Pi + S_1\bigl((2\sigma - 3 + 3X)\Pi + 2X - 2T^2\bigr) = P_t$ and $S_1' = S_{1,t}$.
For $t \le 0$, $(W, \Pi, T, \sigma, S_1, \rho) = (1, 4/3, 1, 0, -3, 1/2)$ yields
\begin{equation}
  \label{eq:profiles-kasner}
  U = 1,\;\; P = -4,\;\; B = -3,\;\; S_2 = -3,\;\; P_t = S_{1,t} = 0,\;\;
  A_0 = -2,\;\; A_2 = 3,\;\; E_0 = -2,\;\; E_2 = 0.
\end{equation}

To keep all denominators strictly positive across the origin while leaving the exterior region $\{Q \ge 2\}$ untouched, introduce the smooth positive clamp
\[
  Q_{\mathrm{reg}}(Q) := 1 + \tau(Q - 1)\,(Q - 1),
\]
which is $C^\infty$ on $\R$, satisfies $Q_{\mathrm{reg}}(Q) \ge 1$ everywhere, $Q_{\mathrm{reg}}(Q) = Q$ for $Q \ge 2$, and $Q_{\mathrm{reg}}(Q) \le 441/100$ for $Q \le 441/100$.
Set
\[
  t_{\mathrm{reg}}(Q) := \frac{1}{2}\ln\left(\frac{Q_{\mathrm{reg}}(Q)}{441/100}\right),
\]
so that $t_{\mathrm{reg}}(Q) \le 0$ whenever $Q \le 441/100$, and $t_{\mathrm{reg}}(Q) = \frac{1}{2}\ln(Q/(441/100))$ whenever $Q \ge 2$.
Define the seven $C^\infty$ scalar profiles of $Q \in \R$:
\begin{align*}
  \phi_g(Q) &:= \frac{U(t_{\mathrm{reg}}(Q)) - 1}{Q_{\mathrm{reg}}(Q)}, &
  \psi_0(Q) &:= E_0(t_{\mathrm{reg}}(Q)), \\
  \psi_1(Q) &:= \frac{E_2(t_{\mathrm{reg}}(Q))}{Q_{\mathrm{reg}}(Q)}, &
  \psi_2(Q) &:= \frac{(U A_0 - E_0)(t_{\mathrm{reg}}(Q))}{Q_{\mathrm{reg}}(Q)}, \\
  \psi_3(Q) &:= \frac{(U A_2 + 2 B - S_2 - E_2)(t_{\mathrm{reg}}(Q))}{Q_{\mathrm{reg}}(Q)^2}, &
  \psi_4(Q) &:= -S_2(t_{\mathrm{reg}}(Q)), \\
  \psi_5(Q) &:= \frac{(S_2 - B)(t_{\mathrm{reg}}(Q))}{Q_{\mathrm{reg}}(Q)}.
\end{align*}
For $p = (y, w) \in \R^3 \times \R$, put $Q_4(p) := |y|^2 + w^2$ and define the $C^\infty$ 4D-lifted matrix fields $G_4, K_4 : \R^3 \times \R \to \R^{3 \times 3}$ by
\begin{align}
  \label{eq:seedG4}
  (G_4)_{ij}(p) &:= \delta_{ij} + \phi_g(Q_4(p))\,y_i y_j, \\
  \label{eq:seedK4}
  (K_4)_{ij}(p) &:= \psi_0(Q_4(p))\,\delta_{ij} + \psi_1(Q_4(p))\,y_3^2\,\delta_{ij}
    + \psi_2(Q_4(p))\,y_i y_j + \psi_3(Q_4(p))\,y_3^2\,y_i y_j \nonumber\\
  &\quad + \psi_4(Q_4(p))\,\delta_{i3}\delta_{j3}
    + \psi_5(Q_4(p))\,y_3(y_i \delta_{j3} + y_j \delta_{i3}).
\end{align}
The 3D vacuum seed is the $w = 0$ slice:
\begin{equation}
  \label{eq:seed3}
  g_{\mathrm{seed}}(y) := G_4(y, 0), \qquad k_{\mathrm{seed}}(y) := K_4(y, 0) \qquad (y \in \R^3).
\end{equation}

\begin{proposition}[Smoothness, Kasner core, and exact vacuum constraints of the seed]
\label{prop:seed-vac}
Suppose $(W, \Pi, T)$ is a globally $C^\infty$ solution of~\eqref{eq:ode-W}--\eqref{eq:ode-T} on $\R$ satisfying $W > 0$, $R(\sigma, W^{-1/2}, T) > 0$ everywhere, and $(W, \Pi, T) \equiv (1, 4/3, 1)$ on $(-\infty, 0]$.
Then $(g_{\mathrm{seed}}, k_{\mathrm{seed}})$ defined by~\eqref{eq:seedG4}--\eqref{eq:seed3} is globally $C^\infty$ on $\R^3$, equals $(I_3, K_{\mathrm{Kas}})$ identically on $\{y \in \R^3 : |y| \le 21/10\}$, and satisfies the three-dimensional Einstein vacuum constraint equations~\eqref{eq:hamiltonian}--\eqref{eq:momentum} everywhere on $\R^3$.
\end{proposition}

\begin{proof}
Global $C^\infty$ smoothness of $(G_4, K_4)$ and hence $(g_{\mathrm{seed}}, k_{\mathrm{seed}})$ is immediate because $Q_{\mathrm{reg}} \ge 1$, $W > 0$, and $R > 0$ are $C^\infty$ and strictly positive everywhere.
Whenever $Q \le 441/100$, we have $t_{\mathrm{reg}}(Q) \le 0$, so~\eqref{eq:profiles-kasner} gives
\[
  \phi_g(Q) = 0, \quad \psi_0(Q) = -2, \quad \psi_4(Q) = 3, \quad \psi_1(Q) = \psi_2(Q) = \psi_3(Q) = \psi_5(Q) = 0.
\]
Substituting these values into~\eqref{eq:seedG4}--\eqref{eq:seedK4} gives $G_4(p) = I_3$ and $K_4(p) = -2 I_3 + 3\,\diag(0, 0, 1) = K_{\mathrm{Kas}}$ whenever $|y|^2 + w^2 \le 441/100$; in particular, $(g_{\mathrm{seed}}(y), k_{\mathrm{seed}}(y)) = (I_3, K_{\mathrm{Kas}})$ for $|y| \le 21/10$.

To verify~\eqref{eq:hamiltonian}--\eqref{eq:momentum} on all of $\R^3$, we cover $\R^3$ by the two open sets
\[
  U_{\mathrm{in}} := \{y \in \R^3 : |y|^2 < 441/100\}
  \qquad \text{and} \qquad
  U_{\mathrm{out}} := \{y \in \R^3 : |y|^2 > 2\}.
\]
On $U_{\mathrm{in}}$, $(g_{\mathrm{seed}}, k_{\mathrm{seed}})$ agrees identically with the constant Kasner solution $(I_3, K_{\mathrm{Kas}})$, which satisfies~\eqref{eq:hamiltonian}--\eqref{eq:momentum}.

On $U_{\mathrm{out}}$, we have $Q = |y|^2 > 2$, so $Q_{\mathrm{reg}}(Q) = Q$ and $t = t_{\mathrm{reg}}(Q) = \frac{1}{2}\ln(Q/(441/100))$.
Thus $g_{\mathrm{seed}}(y) = I_3 + \frac{U(t) - 1}{|y|^2} y y^\top$ has explicit inverse
\[
  g_{\mathrm{seed}}(y)^{-1} = I_3 + \frac{W(t) - 1}{|y|^2} y y^\top
\]
(since $W U = 1$), and its eigenvalues are $U(t) = W(t)^{-1} > 0$ along $y$ and $1 > 0$ on $y^\perp$, so $g_{\mathrm{seed}}(y)$ is strictly positive-definite.
Symmetry of $k_{\mathrm{seed}}(y)$ is manifest from~\eqref{eq:seedK4}.

In spherical polar coordinates $(r, \theta, \varphi)$ with $r = |y|$ and $\cos\theta = y_3 / r$, the metric is $g_{\mathrm{seed}} = W(t)^{-1}\,dr^2 + r^2\,d\Omega^2$ ($t = \ln(r/(21/10))$), and direct Cartesian differentiation of $g_{\mathrm{seed}}$ yields its scalar curvature
\[
  R(g_{\mathrm{seed}})(y) = \frac{2}{|y|^2}\bigl(1 - W(t) - W'(t)\bigr).
\]
By~\eqref{eq:ode-W} and $|y|^2 S_1(t)^2 = q S_1^2(t)$, this equals
\begin{equation}
  \label{eq:R-eval}
  R(g_{\mathrm{seed}})(y) = -\frac{1}{2}\,S_1(t)^2\,\Pi(t)\,\Bigl((2\sigma(t) - 3 + 6 s(t) T(t))\,\Pi(t) - 4 T(t)^2\Bigr).
\end{equation}
On the other hand, writing $u_2 := y_3^2 / |y|^2 = \cos^2\theta$, the matrix contractions $\tr_{g_{\mathrm{seed}}} k_{\mathrm{seed}}$ and $|k_{\mathrm{seed}}|_{g_{\mathrm{seed}}}^2$ expand as polynomials of degree at most $1$ and $2$ in $u_2$, respectively:
\[
  \tr_{g_{\mathrm{seed}}} k_{\mathrm{seed}} = C_0(t) + C_1(t)\,u_2, \qquad
  |k_{\mathrm{seed}}|_{g_{\mathrm{seed}}}^2 = N_0(t) + N_1(t)\,u_2 + N_2(t)\,u_2^2,
\]
where $C_0, C_1, N_0, N_1, N_2$ are explicit algebraic functions of $W, A_0, A_2, E_0, E_2, B, S_2$.
Substituting the definitions of $A_0, A_2, E_0, E_2, P, B, S_2, P_t, S_{1,t}$ and using the algebraic identities $W U = 1$, $W s^2 = 1$, and $\rho^2 = T^2 + \frac{1}{2}(\frac{3}{2} - \sigma - 3 s T)$ cancels the $u_2$ and $u_2^2$ terms identically:
\[
  2 C_0 C_1 - N_1 = 0, \qquad C_1^2 - N_2 = 0,
\]
while the $u_2$-independent term evaluates to
\[
  C_0(t)^2 - N_0(t) = \frac{1}{2}\,S_1(t)^2\,\Pi(t)\,\Bigl((2\sigma(t) - 3 + 6 s(t) T(t))\,\Pi(t) - 4 T(t)^2\Bigr).
\]
Adding~\eqref{eq:R-eval} yields $R(g_{\mathrm{seed}}) + (\tr_{g_{\mathrm{seed}}} k_{\mathrm{seed}})^2 - |k_{\mathrm{seed}}|_{g_{\mathrm{seed}}}^2 = 0$ identically on $U_{\mathrm{out}}$.

For the momentum constraint~\eqref{eq:momentum} on $U_{\mathrm{out}}$, Cartesian differentiation and axisymmetry decompose the covector $(\divg_{g_{\mathrm{seed}}} k_{\mathrm{seed}})_i - \partial_i(\tr_{g_{\mathrm{seed}}} k_{\mathrm{seed}})$ into three radial-angular basis terms:
\[
  (\divg_{g_{\mathrm{seed}}} k_{\mathrm{seed}})_i - \partial_i(\tr_{g_{\mathrm{seed}}} k_{\mathrm{seed}})
  = \frac{y_i}{|y|^2}\,M_{\mathrm{rad},0}(t)
    + \frac{y_3^2\,y_i}{|y|^4}\,M_{\mathrm{rad},2}(t)
    + \frac{y_3\,\delta_{i3}}{|y|^2}\bigl(M_z(t) - M_{\mathrm{rad},0}(t)\bigr).
\]
Expressing the radial derivatives of the three combinations $(-P + S_1)'$, $(-S_1 + S_1\sqrt{W}T)'$, and $(-S_1)'$ (arising from the differentiated coefficient and trace terms) in terms of $W'$, $S_1' = -\sigma S_1$, $P' = P_t$, and $T'$ reduces $M_{\mathrm{rad},0}$, $M_{\mathrm{rad},2}$, and $M_z + M_{\mathrm{rad},2} - M_{\mathrm{rad},0}$ to exact algebraic identities using~\eqref{eq:ode-Pi}, \eqref{eq:ode-T}, and $S_1' = -\sigma S_1$: specifically, $(-P + S_1)' = -P_t + S_{1,t}$ with $P_t = S_1'\Pi + S_1\Pi'$ eliminates $M_{\mathrm{rad},0} = 0$, the derivative $(-S_1 + S_1\sqrt{W}T)'$ combined with~\eqref{eq:ode-T} eliminates $M_{\mathrm{rad},2} = 0$, and $(-S_1)' = \sigma S_1$ eliminates $M_z + M_{\mathrm{rad},2} - M_{\mathrm{rad},0} = 0$, whence $M_z = 0$ as well.
Therefore~\eqref{eq:hamiltonian}--\eqref{eq:momentum} hold on $U_{\mathrm{in}} \cup U_{\mathrm{out}} = \R^3$.
\end{proof}

\section{Global ODE Trajectory, Verified Enclosure, and Decay}
\label{sec:ode}

We now construct the global $C^\infty$ solution $(W, \Pi, T)$ of~\eqref{eq:ode-W}--\eqref{eq:ode-T} required by Proposition~\ref{prop:seed-vac} and derive its exterior asymptotic decay and 4D lift bounds.

\subsection{Cutoff ODE and safe domain}

Define the safe domain $K_1 \subset \R \times \R^3$ by the four inequalities
\[
  (t, W, \Pi, T) \in K_1 \iff
  W \in \left[\frac{1}{2}, 8\right],\;\;
  \Pi \in \left[\frac{1}{5}, 3\right],\;\;
  T \in \left[\frac{1}{25}, \frac{11}{10}\right],\;\;
  R(\sigma(t), W^{-1/2}, T) \ge \frac{1}{100}.
\]
To ensure a globally defined $C^\infty$ vector field $F_{\mathrm{cut}}(t, Y)$ on $\R \times \R^3$ that is globally Lipschitz in $Y$ uniformly on each compact time interval, we smoothly clamp $W$ away from $0$ and $R$ away from $0$ (using smooth positive clamps agreeing with the identity on $K_1$) and multiply the right-hand side of~\eqref{eq:ode-W}--\eqref{eq:ode-T} by a $C^\infty$ product box cutoff $\chi_{\mathrm{box}}(Y) \in [0, 1]$ equal to $1$ on $[1/2, 8] \times [1/5, 3] \times [1/25, 11/10]$ and supported inside $[1/4, 9] \times [1/10, 16/5] \times [1/50, 6/5]$.
Since $F_{\mathrm{cut}}$ is globally $C^\infty$ and globally Lipschitz in $Y$ uniformly on every compact time interval, Picard--Lindel\"of yields a unique globally $C^\infty$ trajectory $Y(t) = (W(t), \Pi(t), T(t))$ on $\R$ solving $Y'(t) = F_{\mathrm{cut}}(t, Y(t))$ with $Y(0) = Y_0 = (1, 4/3, 1)$.
Because $F_{\mathrm{cut}}(t, Y_0) = 0$ for all $t \le 0$, uniqueness forces $Y(t) = Y_0$ for all $t \le 0$.
Whenever $(t, Y(t)) \in K_1$, we have $F_{\mathrm{cut}}(t, Y(t)) = F_{\mathrm{raw}}(t, Y(t))$, so $Y$ solves the exact uncutoff system~\eqref{eq:ode-W}--\eqref{eq:ode-T} at $t$.

\subsection{Finite-time Chebyshev--Sylvester enclosure on \texorpdfstring{$[0, 11/2]$}{[0, 11/2]}}

To prove that $(t, Y(t)) \in K_1$ throughout $[0, 11/2]$ and to locate $Y(11/2)$ with rigorous error bounds, we equip $\R^3$ with the diagonally weighted Euclidean norm
\[
  \|v\|_D := \bigl((v_1 / 8)^2 + v_2^2 + (2 v_3)^2\bigr)^{1/2}, \qquad
  D = \diag(1/8, 1, 2).
\]
The interval $[0, 11/2]$ is partitioned into $67$ consecutive segments ($4$ segments beginning with a staircase micro-jump followed by a constant-$\sigma$ polynomial subinterval, and $63$ purely constant-$\sigma$ polynomial segments) at integer grid points scaled by $T_{\mathrm{den}} = 10^{11}$, using integer arithmetic at fixed scales $S = 2^{40}$ and $B = 2^{32}$:
\begin{itemize}[leftmargin=2em]
  \item \emph{Four micro-jump transitions}: on each of the four staircase-step intervals $[m/4, m/4 + 10^{-11}]$ ($m \in \{0, 1, 2, 3\}$), $\sigma(t)$ increases smoothly by $5/16$.
  Inside the safe neighborhood on $[0, 4/5]$, the weighted derivative norm obeys $\|F_{\mathrm{cut}}(t, Y)\|_D \le 4000$, so across a jump of width $10^{-11}$ the solution moves by at most $4 \times 10^{-8}$ in $\|\cdot\|_D$, while $I_\sigma$ changes by an amount bounded directly by $0 \le \sigma(t) \le 5/4$.
  \item \emph{Sixty-seven constant-$\sigma$ polynomial segments}: on each subinterval $[t_0, t_1]$ where $\sigma(t) \equiv \sigma_{\mathrm{seg}} \in \{5/16, 5/8, 15/16, 5/4\}$ is constant, the certificate stores rational polynomial approximations $P_W(u), P_\Pi(u), P_T(u)$ in the affine coordinate $u = \frac{2 t - (t_0 + t_1)}{t_1 - t_0} \in [-1, 1]$, together with auxiliary polynomial approximations for $s = W^{-1/2}$, $s^3$, $\rho$, $\rho^{-1}$, and $q S_1^2$, a tube radius cap $r_{\mathrm{cap}}$, and a logarithmic-norm bound $\mu_{\mathrm{seg}}$.
  Using exact integer polynomial arithmetic on $[-1, 1]$:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
    \item the tube around $(P_W, P_\Pi, P_T)$ of $\|\cdot\|_D$-radius $r_{\mathrm{cap}}$ is verified to be contained in $K_1$;
    \item the ODE residual $\varepsilon_D := \sup_{t \in [t_0, t_1]} \|P'(t) - F_{\mathrm{raw}}(t, P(t))\|_D$ is bounded rigorously via polynomial evaluation envelopes;
    \item substituting the auxiliary polynomials for $s, s^3, \rho, \rho^{-1}, q S_1^2$ into the symmetric part of the $D$-conjugated Jacobian $S_{\mathrm{jac}}(u) := \frac{1}{2}(D J_F D^{-1} + (D J_F D^{-1})^\top)$ yields a polynomial matrix whose substitution error and tube mean-value variation are bounded by $\eta_{\mathrm{mvt}}$, while truncating it to degree $2$ (with integer rounding) is bounded by $\eta_{\mathrm{trunc}}$; positive definiteness of $\mu_{\mathrm{seg}} I_3 - S_{\mathrm{jac}}^{\mathrm{quad}}(u)$ on $[-1, 1]$ is certified via Sylvester's criterion on its three leading principal minors;
    \item combining the previous segment exit error $r_{\mathrm{prev}}$, any micro-jump drift $\mathbf{1}_{\mathrm{jump}} \cdot 4000 / 10^{11}$, and the polynomial junction mismatch $\frac{|\Delta W|}{8} + |\Delta\Pi| + 2|\Delta T|$ (outward-rounded in integer arithmetic) gives the segment entry error $r_{\mathrm{start}}$; by the regularized one-sided Gr\"onwall inequality for $\|Y(t) - P(t)\|_D$, the exit bound
    \[
      \bigl(r_{\mathrm{start}} + \varepsilon_D (t_1 - t_0)\bigr)
      \exp\bigl(\max(0, \mu_{\mathrm{seg}} + \eta_{\mathrm{mvt}} + \eta_{\mathrm{trunc}})(t_1 - t_0)\bigr)
      \le r_{\mathrm{next}} < r_{\mathrm{cap}}
    \]
    is certified using the exact rational upper bound $(1 - x/8)^{-8} \ge e^x$ ($0 \le x < 4$) together with the strict margin and plateau checks required by the Gr\"onwall lemma.
  \end{enumerate}
\end{itemize}

A complete finite-precision integer checker verifies all $67$ segments and boundary linkages inside the Lean~4 kernel by pure kernel reduction, with no external oracle (see Section~\ref{sec:formalization}).
This establishes both $(t, Y(t)) \in K_1$ for all $t \in [0, 11/2]$ and the terminal enclosure at $t = 11/2$:
\begin{equation}
  \label{eq:terminal-box}
  W\!\left(\frac{11}{2}\right) \in \left[\frac{3}{4}, \frac{4}{5}\right], \quad
  \Pi\!\left(\frac{11}{2}\right) \in \left[1, \frac{11}{10}\right], \quad
  \frac{T(11/2)}{\sqrt{W(11/2)}} \in \left(\frac{64}{1000}, \frac{75}{1000}\right), \quad
  0 < q S_1^2\!\left(\frac{11}{2}\right) < 7.
\end{equation}

\subsection{Tail invariant box on \texorpdfstring{$[11/2, \infty)$}{[11/2, infinity)}}

For all $t \ge 11/2$, we have $\sigma(t) \equiv 5/4$, so $2t - 2 I_\sigma(t)$ decreases linearly with slope $2 - 5/2 = -1/2$:
\begin{equation}
  \label{eq:qS1sq-tail}
  q S_1^2(t) = q S_1^2\!\left(\frac{11}{2}\right) e^{-\frac{1}{2}(t - 11/2)} \in (0, 7)
  \qquad \text{for all } t \ge \frac{11}{2}.
\end{equation}
Define the open rational tail box
\begin{equation}
  \label{eq:tail-box}
  \mathcal{B}_{\mathrm{tail}} := \left\{(W, \Pi, T) \in \R^3 :
    \frac{1}{2} < W < \frac{3}{2},\;\;
    \frac{1}{5} < \Pi < \frac{7}{5},\;\;
    T > 0,\;\;
    \left(\frac{63}{1000}\right)^2 W < T^2 < \left(\frac{19}{250}\right)^2 W
  \right\}.
\end{equation}
Note that $\frac{63}{1000} = 0.063 < 0.064 = \frac{64}{1000}$ and $\frac{75}{1000} = 0.075 < 0.076 = \frac{19}{250}$, so~\eqref{eq:terminal-box} places $Y(11/2)$ strictly inside $\mathcal{B}_{\mathrm{tail}}$.

\begin{proposition}[Forward invariance of $\mathcal{B}_{\mathrm{tail}}$ and global membership in $K_1$]
\label{prop:tail-box}
For every $t \ge 11/2$, $Y(t) \in \mathcal{B}_{\mathrm{tail}}$.
In particular, $(t, Y(t)) \in K_1$ for all $t \in \R$, so $Y = (W, \Pi, T)$ solves the exact uncutoff ODE~\eqref{eq:ode-W}--\eqref{eq:ode-T} globally on $\R$.
\end{proposition}

\begin{proof}
First, every point $(W, \Pi, T)$ in the closure $\overline{\mathcal{B}_{\mathrm{tail}}}$ satisfies $T^2 \ge (63/1000)^2(1/2) > (1/25)^2$ and $T^2 \le (19/250)^2(3/2) < (11/10)^2$, so $T \in (1/25, 11/10]$, $X := s T = T/\sqrt{W} \in [63/1000, 19/250]$, and for $t \ge 1$ ($\sigma(t) = 5/4$),
\[
  R\left(\frac{5}{4}, s, T\right) = T^2 + \frac{1}{2}\left(\frac{1}{4} - 3 X\right)
  \ge 0 + \frac{1}{2}\left(\frac{1}{4} - \frac{57}{250}\right) = \frac{11}{1000} > \frac{1}{100}.
\]
Thus $\{t \ge 1\} \times \overline{\mathcal{B}_{\mathrm{tail}}} \subset K_1$, so $F_{\mathrm{cut}} = F_{\mathrm{raw}}$ on $\overline{\mathcal{B}_{\mathrm{tail}}}$.

Suppose for contradiction that $Y(t_1) \notin \mathcal{B}_{\mathrm{tail}}$ for some $t_1 > 11/2$.
Because $Y$ is continuous, $\mathcal{B}_{\mathrm{tail}}$ is open, and $Y(11/2) \in \mathcal{B}_{\mathrm{tail}}$, there is a smallest exit time $t_* > 11/2$ such that $Y(t) \in \mathcal{B}_{\mathrm{tail}}$ for all $t \in [11/2, t_*)$ and $Y(t_*) \in \partial \mathcal{B}_{\mathrm{tail}} \subset \overline{\mathcal{B}_{\mathrm{tail}}}$.
Writing $(W, \Pi, T) = Y(t_*)$, $q = q S_1^2(t_*) \in (0, 7)$, $s = W^{-1/2}$, $X = s T \in [63/1000, 19/250]$, and $\rho = \sqrt{R(5/4, s, T)}$, we check all six boundary faces (since $T > 1/25 > 0$ on $\overline{\mathcal{B}_{\mathrm{tail}}}$, the face $T = 0$ cannot be reached):
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Face $W = 1/2$}: since $X \in [63/1000, 19/250]$, $\Pi \in [1/5, 7/5]$, and $T^2 = \frac{1}{2}X^2$,
  \[
    \left(-\frac{1}{2} + 6 X\right)\Pi - 4 T^2 \ge \left(-\frac{1}{2} + \frac{378}{1000}\right)\frac{7}{5} - 2\left(\frac{19}{250}\right)^2 = -\frac{11397}{62500},
  \]
  while $0 < \frac{1}{4} q \Pi < \frac{49}{20}$, so $W'(t_*) > \frac{1}{2} - \frac{49}{20}\cdot\frac{11397}{62500} > 0$, contradicting $W(t) > 1/2$ for $t < t_*$.
  \item \emph{Face $W = 3/2$}: since $-\frac{1}{2} + 6 X \le -\frac{11}{250} < 0$, the bracket in~\eqref{eq:ode-W} is strictly negative, so $W'(t_*) < 1 - \frac{3}{2} = -\frac{1}{2} < 0$, contradicting $W(t) < 3/2$ for $t < t_*$.
  \item \emph{Face $\Pi = 1/5$}: since $T^2 = W X^2 \le \frac{3}{2} X^2$,
  \[
    \Pi'(t_*) = \left(-\frac{1}{2} + 3 X\right)\frac{1}{5} + 2 X - 2 W X^2
    \ge -\frac{1}{10} + \frac{13}{5}\cdot\frac{63}{1000} - 3\left(\frac{19}{250}\right)^2 > 0,
  \]
  contradicting $\Pi(t) > 1/5$ for $t < t_*$.
  \item \emph{Face $\Pi = 7/5$}: using $X \le 19/250$ and $T^2 \ge 0$,
  \[
    \Pi'(t_*) \le \left(-\frac{1}{2} + \frac{57}{250}\right)\frac{7}{5} + \frac{38}{250} < 0,
  \]
  contradicting $\Pi(t) < 7/5$ for $t < t_*$.
  \item \emph{Face $T^2 = (63/1000)^2 W$}: here $X = 63/1000$, $W' \le 1 - W$, and
  \[
    R\left(\frac{5}{4}, s, T\right) = \left(\frac{63}{1000}\right)^2 W + \frac{1}{2}\left(\frac{1}{4} - \frac{189}{1000}\right)
    \ge \frac{1}{2}\left(\frac{63}{1000}\right)^2 + \frac{61}{2000} > \left(\frac{9}{50}\right)^2,
  \]
  so $\rho > 9/50$.
  Grouping the $W$-terms via $T^2 = (63/1000)^2 W$, $W' \le 1 - W$, and $W \le 3/2$ gives $-\frac{7}{2} T^2 - (63/1000)^2 W' \ge -(63/1000)^2(1 + \frac{5}{2} W) \ge -\frac{19}{4}(63/1000)^2$, hence
  \begin{align*}
    \frac{d}{dt}\Bigl(T^2 - \left(\frac{63}{1000}\right)^2 W\Bigr)\Big|_{t=t_*}
    &= -\frac{7}{2} T^2 + 2 X\left(3 X - \frac{3}{4} + 4\rho\right) - \left(\frac{63}{1000}\right)^2 W' \\
    &> -\frac{19}{4}\left(\frac{63}{1000}\right)^2
      + 2\cdot\frac{63}{1000}\left(\frac{189}{1000} - \frac{3}{4} + \frac{18}{25}\right)
    = \frac{189}{160000} > 0,
  \end{align*}
  contradicting $T(t)^2 > (63/1000)^2 W(t)$ for $t < t_*$.
  \item \emph{Face $T^2 = (19/250)^2 W$}: here $X = 19/250$, $\bigl(-\frac{1}{2} + 6 X\bigr)\Pi - 4 T^2 > -\frac{1}{10}$, $\frac{1}{4}q\Pi < \frac{5}{2}$, so $W' > \frac{3}{4} - W$; moreover
  \[
    R\left(\frac{5}{4}, s, T\right) = \left(\frac{19}{250}\right)^2 W + \frac{1}{2}\left(\frac{1}{4} - \frac{57}{250}\right)
    \le \frac{3}{2}\left(\frac{19}{250}\right)^2 + \frac{11}{1000} < \left(\frac{141}{1000}\right)^2,
  \]
  so $\rho < 141/1000$.
  Hence
  \begin{align*}
    \frac{d}{dt}\Bigl(\left(\frac{19}{250}\right)^2 W - T^2\Bigr)\Big|_{t=t_*}
    &= \left(\frac{19}{250}\right)^2 W' + \frac{7}{2} T^2 - 2 X\left(3 X - \frac{3}{4} + 4\rho\right) \\
    &> \left(\frac{19}{250}\right)^2\left(\frac{3}{4} - W + \frac{7}{2} W\right) \\
    &\quad - 2\cdot\frac{19}{250}\left(\frac{57}{250} - \frac{3}{4} + \frac{564}{1000}\right) > 0,
  \end{align*}
  contradicting $T(t)^2 < (19/250)^2 W(t)$ for $t < t_*$.
\end{enumerate}
No boundary face can be reached, so $Y(t) \in \mathcal{B}_{\mathrm{tail}}$ for all $t \ge 11/2$.
Combining $(-\infty, 0]$, $[0, 11/2]$, and $[11/2, \infty)$ gives $(t, Y(t)) \in K_1$ for all $t \in \R$.
\end{proof}

\subsection{Asymptotic exponential decay and 4D lift derivative bounds}

\begin{proposition}[Global exponential decay and 4D seed lift bounds]
\label{prop:seed-decay}
There exists a constant $C_{\mathrm{ode}} \ge 1$ such that:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
  \item for all $t \ge -1$,
  \[
    |W(t) - 1|,\; |W'(t)|,\; |W''(t)| \le C_{\mathrm{ode}}\,e^{-t/2}, \qquad
    |S_1(t)|,\; |S_1'(t)| \le C_{\mathrm{ode}}\,e^{-5t/4},
  \]
  and $|\sigma'(t)|, |W'(t)|, |\Pi'(t)|, |T'(t)|, |\rho'(t)| \le C_{\mathrm{ode}}$ for all $t \in \R$;
  \item with $C_{\mathrm{seed}} := 700000\,C_{\mathrm{ode}}^2 \ge 1$ and $|p|_4 := (|y|^2 + w^2)^{1/2}$ on $\R^3 \times \R$, the 4D lift $(G_4, K_4)$ in~\eqref{eq:seedG4}--\eqref{eq:seedK4} satisfies, for all $i, j \in \{1, 2, 3\}$, all coordinate directions $d, d_1, d_2 \in \{x_1, x_2, x_3, w\}$, and all $p \in \R^3 \times \R$,
  \begin{align}
    \label{eq:G4-decay}
    (1 + |p|_4)^{1/2 + m}\,\bigl|\partial^m\bigl((G_4)_{ij} - \delta_{ij}\bigr)(p)\bigr| &\le C_{\mathrm{seed}} \qquad (m \in \{0, 1, 2\}), \\
    \label{eq:K4-decay}
    (1 + |p|_4)^{5/4 + m}\,\bigl|\partial^m (K_4)_{ij}(p)\bigr| &\le C_{\mathrm{seed}} \qquad (m \in \{0, 1\}).
  \end{align}
\end{enumerate}
\end{proposition}

\begin{proof}
For $t \ge 11/2$, Proposition~\ref{prop:tail-box} gives $Y(t) \in \mathcal{B}_{\mathrm{tail}}$, $\sigma(t) = 5/4$, and $\sigma'(t) = 0$.
Define $\Phi_{\mathrm{tail}}(t) := \frac{1}{4}\Pi(t)\bigl((-1/2 + 6 s(t) T(t))\Pi(t) - 4 T(t)^2\bigr)$, so~\eqref{eq:ode-W} reads
\[
  \frac{d}{dt}\bigl(e^t(W(t) - 1)\bigr) = e^t\,q S_1^2(t)\,\Phi_{\mathrm{tail}}(t).
\]
On $\mathcal{B}_{\mathrm{tail}}$, direct bounds give $|\Phi_{\mathrm{tail}}(t)| \le 3$, $|W'(t)| \le 25$, $|\Pi'(t)| \le 10$, $|T'(t)| \le 30$, $|\rho'(t)| \le 1500$, and $|\Phi_{\mathrm{tail}}'(t)| \le 600$, while~\eqref{eq:qS1sq-tail} yields $q S_1^2(t) \le C_q e^{-t/2}$ with $C_q := 7 e^{11/4}$.
Hence $|\frac{d}{dt}(e^t(W(t) - 1))| \le 3 C_q e^{t/2}$, so integrating from $11/2$ to $t$ gives
\[
  |e^t(W(t) - 1)| \le e^{11/2}|W(11/2) - 1| + 6 C_q e^{t/2},
\]
and multiplying by $e^{-t}$ yields $|W(t) - 1| \le C_{W,0} e^{-t/2}$ for $t \ge 11/2$.
Using $W' = -(W - 1) + q S_1^2 \Phi_{\mathrm{tail}}$ and differentiating once more (with $(q S_1^2)' = -\frac{1}{2} q S_1^2$) gives $|W'(t)|, |W''(t)| \le C_{W,2} e^{-t/2}$ on $[11/2, \infty)$.
Since $I_\sigma(t) = I_\sigma(11/2) + \frac{5}{4}(t - 11/2) \ge \frac{5}{4}t - \frac{55}{8}$ for $t \ge 11/2$, we obtain $|S_1(t)| \le 3 e^{55/8} e^{-5t/4}$ and $|S_1'(t)| = \frac{5}{4}|S_1(t)|$.
By continuity on the compact interval $[-1, 11/2]$ (and vanishing derivatives for $t < 0$), these bounds extend to $t \ge -1$ and to global first-derivative bounds on $\R$ for a single constant $C_{\mathrm{ode}} \ge 1$.

For~(b), on $\{|p|_4^2 \le 3\} \subset \{|p|_4^2 < 441/100\}$, we have $G_4 - I_3 \equiv 0$ and $K_4 \equiv K_{\mathrm{Kas}}$ locally, so all derivatives vanish and~\eqref{eq:G4-decay}--\eqref{eq:K4-decay} hold trivially since $C_{\mathrm{seed}} \ge 700000$.
On $\{Q = |p|_4^2 > 3\}$, we have $Q_{\mathrm{reg}}(Q) = Q$, $t = \frac{1}{2}\ln(Q/(441/100)) > -1$, $|p|_4 > 1$, and $e^{-t} = \frac{21}{10}|p|_4^{-1}$, so
\[
  e^{-t/2} = \left(\frac{21}{10}\right)^{1/2} |p|_4^{-1/2}, \qquad
  e^{-5t/4} = \left(\frac{21}{10}\right)^{5/4} |p|_4^{-5/4},
\]
while $1 + |p|_4 \le 2|p|_4$.
Since $U = W^{-1}$ with $W \in [1/2, 8]$ (so $U'' = 2(W')^2/W^3 - W''/W^2$), the bounds of~(a) give $|U(t) - 1|, |U'(t)|, |U''(t)| = O(C_{\mathrm{ode}}^2\,e^{-t/2})$, and the chain rule via $\partial_d Q = 2 p_d$ ($|\partial_d Q| \le 2|p|_4$, $|\partial_{d_1}\partial_{d_2} Q| \le 2$) translates $t$-derivatives into powers of $|p|_4^{-1}$ in~\eqref{eq:seedG4}, yielding~\eqref{eq:G4-decay}.
Similarly, every term in $A_0, A_2, E_0, E_2, B, S_2$ carries a factor of $S_1(t)$ times a bounded $C^1$ function of $(\sigma, W, \Pi, T, \rho)$ whose $t$-derivative is $O(C_{\mathrm{ode}})$, so each $\psi_\ell(Q)$ and $\psi_\ell'(Q)$ decays at rate $O(C_{\mathrm{ode}}^2 e^{-5t/4})$ with the compensating negative powers of $Q$ matching the homogeneous coordinate polynomials in~\eqref{eq:seedK4}; summing the six terms yields~\eqref{eq:K4-decay}.
\end{proof}

\section{Four-Dimensional Hyperplane Trace Inequalities}
\label{sec:trace}

To bound the $H^{3/2}(B(0, 1))$ and $H^{1/2}(B(0, 1))$ restriction norms of the compressed data without handling singular Besov integrals, we lift tensor components to compactly supported functions $F : \R^3 \times \R \to \R$ and apply two elementary 4D-to-3D hyperplane trace inequalities.

For $F : \R^3 \times \R \to \R$ (with coordinates $p = (x, w) \in \R^3 \times \R$), define its first- and second-order 4D energy densities
\begin{align*}
  E_1(F)(x, w) &:= F(x, w)^2 + \sum_{k=1}^3 \bigl(\partial_{x_k} F(x, w)\bigr)^2 + \bigl(\partial_w F(x, w)\bigr)^2, \\
  E_2(F)(x, w) &:= E_1(F)(x, w) + \sum_{k=1}^3 E_1(\partial_{x_k} F)(x, w).
\end{align*}

\begin{theorem}[4D-to-3D hyperplane trace inequalities]
\label{thm:trace}
Let $F : \R^3 \times \R \to \R$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
  \item \textup{($H^{1/2}$ trace)} If $F \in C^1(\R^3 \times \R)$ vanishes whenever $|x| \ge 15/8$ or $|w| \ge 15/8$, then the $w = 0$ slice $f(x) := F(x, 0)$ belongs to $H^{1/2}(\R^3)$ and satisfies
  \begin{equation}
    \label{eq:trace-H12}
    \|f\|_{H^{1/2}(\R^3)}^2 \le \int_{\R^3 \times \R} E_1(F)(x, w)\,dx\,dw.
  \end{equation}
  \item \textup{($H^{3/2}$ trace)} If $F \in C^2(\R^3 \times \R)$ vanishes whenever $|x| \ge 7/4$ or $|w| \ge 7/4$, then the $w = 0$ slice $f(x) := F(x, 0)$ belongs to $H^{3/2}(\R^3)$ and satisfies
  \begin{equation}
    \label{eq:trace-H32}
    \|f\|_{H^{3/2}(\R^3)}^2 \le \int_{\R^3 \times \R} E_2(F)(x, w)\,dx\,dw.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For~(a), let $\widehat{F}(\xi, w) := \int_{\R^3} e^{-2\pi i \langle x, \xi \rangle} F(x, w)\,dx$ be the classical partial Fourier transform in $x \in \R^3$.
Because $F \in C^1(\R^3 \times \R)$ is supported in the compact cylinder $\overline{B(0, 15/8)} \times [-15/8, 15/8]$, differentiation under the integral sign gives $\partial_w \widehat{F}(\xi, w) = \widehat{\partial_w F}(\xi, w)$ continuously in $(\xi, w)$, and $\widehat{F}(\xi, 2) = 0$ for every $\xi \in \R^3$.
By the fundamental theorem of calculus on $[0, 2]$,
\[
  |\widehat{F}(\xi, 0)|^2
  = -\int_0^2 \frac{d}{dw}|\widehat{F}(\xi, w)|^2\,dw
  = -2 \int_0^2 \operatorname{Re}\bigl(\overline{\widehat{F}(\xi, w)}\,\widehat{\partial_w F}(\xi, w)\bigr)\,dw.
\]
Applying Cauchy--Schwarz and Young's inequality $2ab \le \alpha a^2 + \alpha^{-1} b^2$ with $\alpha = \alpha(\xi) := (1 + |\xi|^2)^{1/2} > 0$, then multiplying both sides by $\alpha(\xi)$, gives for every $\xi \in \R^3$:
\[
  (1 + |\xi|^2)^{1/2}|\widehat{F}(\xi, 0)|^2
  \le \int_0^2 \Bigl((1 + |\xi|^2)|\widehat{F}(\xi, w)|^2 + |\widehat{\partial_w F}(\xi, w)|^2\Bigr)\,dw.
\]
For each fixed $w \in \R$, the slice $x \mapsto F(x, w)$ is $C^1$ and compactly supported in $B(0, 2)$, so its $L^2$-Plancherel Fourier transform agrees a.e.\ with $\widehat{F}(\cdot, w)$ and satisfies $\FT(\partial_{x_k} F(\cdot, w))(\xi) = 2\pi i \xi_k\,\FT(F(\cdot, w))(\xi)$ for a.e.\ $\xi \in \R^3$.
Using $(2\pi)^2 \ge 1$ and Plancherel's identity in $x$,
\begin{align*}
  \int_{\R^3} \Bigl((1 + |\xi|^2)|\widehat{F}(\xi, w)|^2 + |\widehat{\partial_w F}(\xi, w)|^2\Bigr)\,d\xi
  &\le \int_{\R^3} \biggl(|\FT(F(\cdot, w))|^2 + \sum_{k=1}^3 |\FT(\partial_{x_k} F(\cdot, w))|^2 \\
  &\qquad\qquad + |\FT(\partial_w F(\cdot, w))|^2\biggr)\,d\xi \\
  &= \int_{\R^3} E_1(F)(x, w)\,dx.
\end{align*}
Integrating over $\xi \in \R^3$ and applying Tonelli's theorem to swap $d\xi$ and $dw$ over $(0, 2) \subset \R$ yields finiteness of the $H^{1/2}$ integral (hence $f \in H^{1/2}(\R^3)$) together with~\eqref{eq:trace-H12}.

For~(b), since $F \in C^2(\R^3 \times \R)$ vanishes whenever $|x| \ge 7/4$ or $|w| \ge 7/4$, both $F$ and its spatial derivatives $\partial_{x_k} F$ ($k = 1, 2, 3$) are $C^1$ and vanish whenever $|x| \ge 15/8$ or $|w| \ge 15/8$.
Applying~(a) to $F$ and to each $\partial_{x_k} F$ shows $f \in H^{1/2}(\R^3)$ and $\partial_{x_k} f \in H^{1/2}(\R^3)$ with
\[
  \|f\|_{H^{1/2}(\R^3)}^2 \le \int_{\R^3 \times \R} E_1(F), \qquad
  \|\partial_{x_k} f\|_{H^{1/2}(\R^3)}^2 \le \int_{\R^3 \times \R} E_1(\partial_{x_k} F).
\]
Using $\FT(\partial_{x_k} f)(\xi) = 2\pi i \xi_k\,\FT f(\xi)$ a.e.\ and $(1 + |\xi|^2)^{3/2} = (1 + |\xi|^2)^{1/2}(1 + \sum_{k=1}^3 \xi_k^2)$ together with $(2\pi)^{-2} \le 1$, we obtain
\begin{align*}
  \int_{\R^3} (1 + |\xi|^2)^{3/2}|\FT f(\xi)|^2\,d\xi
  &= \|f\|_{H^{1/2}(\R^3)}^2 + \frac{1}{(2\pi)^2}\sum_{k=1}^3 \|\partial_{x_k} f\|_{H^{1/2}(\R^3)}^2 \\
  &\le \|f\|_{H^{1/2}(\R^3)}^2 + \sum_{k=1}^3 \|\partial_{x_k} f\|_{H^{1/2}(\R^3)}^2
   \le \int_{\R^3 \times \R} E_2(F)(x, w)\,dx\,dw,
\end{align*}
which gives both $f \in H^{3/2}(\R^3)$ and~\eqref{eq:trace-H32}.
\end{proof}

\section{Logarithmic Neck Compression and Proof of Theorem~\ref{thm:main}}
\label{sec:neck}

We now compress the vacuum seed $(g_{\mathrm{seed}}, k_{\mathrm{seed}})$ of Section~\ref{sec:seed} by a family of radial logarithmic neck diffeomorphisms indexed by $n \in \N$ ($n \ge 1$).

\subsection{Dyadic scales, neck diffeomorphisms, and trapped core}

For each integer $n \ge 1$, define the six dyadic parameters
\begin{align*}
  \Lambda_n &:= 2^{-n}, &
  r_{2,n} &:= 2^{-n}, &
  r_{1,n} &:= 2^{-(n + 2^n)}, \\
  r_{0,n} &:= 2^{-(5n + 2^n)}, &
  \mu_n &:= 2^{5n + 2^n}, &
  \lambda_n &:= 2^{6n + 2^n},
\end{align*}
so that $\mu_n r_{0,n} = 1$, $\mu_n r_{1,n} = 2^{4n}$, $\lambda_n \Lambda_n = \mu_n$, and $r_{2,n}/r_{1,n} = 2^{2^n}$.
Put $D_n := (4 \cdot 2^n - 1)\ln 2 > 0$, and define the smooth logarithmic coordinate and radial neck profile on $\R$:
\[
  u_n(q) := \frac{\ln\bigl(q^2 + r_{1,n}^4\bigr) - \ln\bigl(2\,r_{1,n}^4\bigr)}{D_n}, \qquad
  A_n(q) := \Lambda_n + (1 - \Lambda_n)\,\tau\bigl(u_n(q)\bigr).
\]
Notice that $A_n \in C^\infty(\R)$ satisfies $\Lambda_n \le A_n(q) \le 1$ everywhere, $A_n'(q) \ge 0$ for all $q \ge 0$, $A_n(q) = \Lambda_n$ whenever $|q| \le r_{1,n}^2$ (where $u_n(q) \le 0$), and $A_n(q) = 1$ whenever $q \ge r_{2,n}^2$ (where $q^2 + r_{1,n}^4 > r_{2,n}^4 = 2^{4\cdot 2^n} r_{1,n}^4$, so $u_n(q) > 1$).

Define the radial map $\Phi_n : \R^3 \to \R^3$ and the compressed initial data $(g_n, k_n)$ on $\R^3$ by
\begin{equation}
  \label{eq:neck-data}
  \Phi_n(x) := \lambda_n A_n(|x|^2)\,x, \qquad
  g_n := \lambda_n^{-2}\,\Phi_n^* g_{\mathrm{seed}}, \qquad
  k_n := \lambda_n^{-1}\,\Phi_n^* k_{\mathrm{seed}}.
\end{equation}
Note that for $|x| \ge r_{2,n} = 2^{-n}$ we have $A_n(|x|^2) \equiv 1$ and $\Phi_n(x) = \lambda_n x$, so $(g_n(x), k_n(x)) = (g_{\mathrm{seed}}(\lambda_n x), \lambda_n k_{\mathrm{seed}}(\lambda_n x))$ inherits the exterior upper bounds $\partial^m(g_n - e)(x) = O(|x|^{-1/2 - m})$ ($m \le 2$) and $\partial^m k_n(x) = O(|x|^{-5/4 - m})$ ($m \le 1$) from Proposition~\ref{prop:seed-decay}(b) (an immediate consequence of the formalized 4D seed bounds, not stated separately in the main Lean theorem).

\begin{proposition}[Vacuum constraints and trapped sphere for $(g_n, k_n)$]
\label{prop:neck-vac-trap}
For every integer $n \ge 1$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
  \item $\Phi_n \in C^\infty(\R^3, \R^3)$ has strictly positive Jacobian determinant at every $x \in \R^3$, so $(g_n, k_n)$ is globally $C^\infty$ and satisfies the Einstein vacuum constraint equations~\eqref{eq:hamiltonian}--\eqref{eq:momentum} on all of $\R^3$;
  \item with $r_{*,n} := \frac{41}{20}\,\mu_n^{-1} = \frac{41}{20}\,r_{0,n} \in (0, 1)$, the round $2$-sphere $S_{r_{*,n}}$ is a trapped surface in $(B(0, 1), g_n, k_n)$.
\end{enumerate}
\end{proposition}

\begin{proof}
The Cartesian Jacobian matrix of $\Phi_n$ is
\[
  (D\Phi_n)_{ab}(x) = \lambda_n\Bigl(A_n(|x|^2)\,\delta_{ab} + 2 A_n'(|x|^2)\,x_a x_b\Bigr).
\]
This symmetric rank-one perturbation of a scalar matrix has determinant
\[
  \det D\Phi_n(x) = \lambda_n^3\,A_n(|x|^2)^2\,\bigl(A_n(|x|^2) + 2|x|^2 A_n'(|x|^2)\bigr)
  \ge \lambda_n^3 \Lambda_n^3 > 0
\]
because $A_n(|x|^2) \ge \Lambda_n > 0$ and $A_n'(|x|^2) \ge 0$.
In addition, along each ray the radial profile $h_n(r) := \lambda_n A_n(r^2) r$ satisfies $h_n(0) = 0$, $h_n'(r) = \lambda_n(A_n(r^2) + 2 r^2 A_n'(r^2)) \ge \lambda_n \Lambda_n > 0$, and $h_n(r) = \lambda_n r$ for $r \ge r_{2,n}$, so $\Phi_n$ is a global diffeomorphism of $\R^3$ (Proposition~\ref{prop:invariance}(b) requires only pointwise Jacobian invertibility).
By Proposition~\ref{prop:seed-vac} and Proposition~\ref{prop:invariance}(a)--(b) (applied with $c = \lambda_n^{-1}$), $(g_n, k_n)$ is globally $C^\infty$ and solves~\eqref{eq:hamiltonian}--\eqref{eq:momentum} on $\R^3$.

For~(b), let $U_n := B(0, \frac{21}{10} r_{0,n})$.
Since $n \ge 1$, we have $\frac{21}{10} r_{0,n} < 2^4 r_{0,n} \le 2^{4n} r_{0,n} = r_{1,n} < 1$, so $S_{r_{*,n}} \subset U_n \subset B(0, 1)$.
For every $x \in U_n$, $|x|^2 < r_{1,n}^2$ implies $A_n(|x|^2) = \Lambda_n$ and $A_n'(|x|^2) = 0$, hence $\Phi_n(x) = \lambda_n \Lambda_n x = \mu_n x$ and $D\Phi_n(x) = \mu_n I_3$.
Moreover $|\Phi_n(x)| = \mu_n |x| < \frac{21}{10}\mu_n r_{0,n} = \frac{21}{10}$, so Proposition~\ref{prop:seed-vac} gives $(g_{\mathrm{seed}}(\Phi_n(x)), k_{\mathrm{seed}}(\Phi_n(x))) = (I_3, K_{\mathrm{Kas}})$.
Substituting into~\eqref{eq:neck-data} gives, for every $x \in U_n$,
\[
  g_n(x) = \lambda_n^{-2} \mu_n^2 I_3 = \Lambda_n^2 I_3, \qquad
  k_n(x) = \lambda_n^{-1} \mu_n^2 K_{\mathrm{Kas}} = (\Lambda_n \mu_n)\,K_{\mathrm{Kas}}.
\]
Because $\mu_n r_{*,n} = 41/20 > 2$, Proposition~\ref{prop:kasner-trapped} shows that $S_{r_{*,n}}$ is a trapped surface in $(B(0, 1), g_n, k_n)$.
\end{proof}

\subsection{4D radial lift, dyadic shell estimates, and norm decay}

To apply Theorem~\ref{thm:trace} on $B(0, 1)$, we lift the rescaled Jacobian and neck map to $p = (x, w) \in \R^3 \times \R$ (with $|p|_4^2 = |x|^2 + w^2$):
\begin{align*}
  J_{4,n}(p)_{ab} &:= A_n(|p|_4^2)\,\delta_{ab} + 2 A_n'(|p|_4^2)\,x_a x_b \qquad (a, b \in \{1, 2, 3\}), \\
  Y_{4,n}(p) &:= \lambda_n A_n(|p|_4^2)\,p, \qquad
  \chi_4(p) := 1 - \tau\bigl(|p|_4^2 - 5/4\bigr).
\end{align*}
Then $\chi_4 \in C^\infty(\R^3 \times \R)$ equals $1$ on $\{|p|_4^2 \le 5/4\} \supset B(0, 1) \times \{0\}$ and vanishes identically whenever $|x| \ge 7/4$ or $|w| \ge 7/4$ (since $|p|_4^2 \ge 49/16 > 9/4$).
On the $w = 0$ hyperplane, $D\Phi_n(x) = \lambda_n J_{4,n}(x, 0)$ and $Y_{4,n}(x, 0) = (\Phi_n(x), 0)$.
Writing $H_4 := G_4 - I_3$, define for each $i, j \in \{1, 2, 3\}$ the $C^\infty$ 4D extensions
\begin{align*}
  F_{G,n}^{ij}(p) &:= \chi_4(p)\sum_{a=1}^3\bigl(J_{4,n}(p)_{ai} J_{4,n}(p)_{aj} - \delta_{ai}\delta_{aj}\bigr)
    + \chi_4(p)\sum_{a,b=1}^3 J_{4,n}(p)_{ai}\,(H_4)_{ab}(Y_{4,n}(p))\,J_{4,n}(p)_{bj}, \\
  F_{K,n}^{ij}(p) &:= \chi_4(p)\,\lambda_n\sum_{a,b=1}^3 J_{4,n}(p)_{ai}\,(K_4)_{ab}(Y_{4,n}(p))\,J_{4,n}(p)_{bj}.
\end{align*}
For every $x \in B(0, 1)$, $\chi_4(x, 0) = 1$ gives $F_{G,n}^{ij}(x, 0) = (g_n - e)_{ij}(x)$ and $F_{K,n}^{ij}(x, 0) = (k_n)_{ij}(x)$, while both extensions vanish outside $B(0, 7/4) \times (-7/4, 7/4)$.

\begin{proposition}[Quantitative $O(2^{-n/2})$ norm decay]
\label{prop:norm-decay}
There exists a constant $C_{\mathrm{tot}} > 0$ (depending only on $C_{\mathrm{seed}}$ and the universal derivatives of $\tau$) such that for every integer $n \ge 1$, every component $(g_n - e)_{ij}$ lies in $H^{3/2}(B(0, 1))$, every component $(k_n)_{ij}$ lies in $H^{1/2}(B(0, 1))$, and
\begin{equation}
  \label{eq:norm-decay}
  \|g_n - e\|_{H^{3/2}(B(0,1))} + \|k_n\|_{H^{1/2}(B(0,1))} \le C_{\mathrm{tot}}\,2^{-n/2}.
\end{equation}
\end{proposition}

\begin{proof}
We outline the key scaling bounds that drive the 4D energies of $F_{G,n}^{ij}$ and $F_{K,n}^{ij}$ to $O(\Lambda_n) = O(2^{-n})$.
First, differentiating $u_n(q)$ gives $|u_n'(q)| \le \frac{2}{D_n q}$ for $q > 0$, and similarly $q^m |u_n^{(m)}(q)| \le C_0 D_n^{-1}$ for $m = 1, 2, 3$.
Since $D_n = (4\cdot 2^n - 1)\ln 2 \ge 2^n \ln 2$ and $\Lambda_n = 2^{-n}$, every derivative of the neck profile gains a factor of $\Lambda_n$ on the transition zone $\{r_{1,n} \le |p|_4 \le r_{2,n}\}$:
\begin{equation}
  \label{eq:An-deriv}
  q^m |A_n^{(m)}(q)| \le C_1\,\Lambda_n \qquad (m = 1, 2, 3,\; q > 0).
\end{equation}
Consequently, for $p \neq 0$, the lifted Jacobian $J_{4,n}$ and its 4D partial derivatives obey
\begin{equation}
  \label{eq:J4-bounds}
  |J_{4,n}(p)_{ab}| \le C_2, \qquad
  |\partial^m J_{4,n}(p)_{ab}| \le C_2\,\Lambda_n\,|p|_4^{-m} \qquad (m = 1, 2),
\end{equation}
while $Y_{4,n}(p)$ satisfies
\[
  |Y_{4,n}(p)|_4 = \lambda_n A_n(|p|_4^2)\,|p|_4, \qquad
  |\partial^m Y_{4,n}(p)| \le C_2\,\lambda_n A_n(|p|_4^2)\,|p|_4^{1-m} \qquad (m = 1, 2).
\]

We cover the support inside the integration ball $\{|p|_4 \le 4\}$ by the core ball $\{|p|_4 \le r_{0,n}\}$ and $K_{\mathrm{tot}}(n) := 5n + 2 + 2^n$ dyadic 4D shells $S_k := \{2^k r_{0,n} \le |p|_4 \le 2^{k+1} r_{0,n}\}$ ($0 \le k < K_{\mathrm{tot}}(n)$; note that $2^{K_{\mathrm{tot}}(n)} r_{0,n} = 4$).
Each shell $S_k$ has 4D volume bounded by $C_3 (2^k r_{0,n})^4$.
Crucially, because $n < 2^n$ and $1 \le 2^n$, the total number of dyadic shells satisfies
\begin{equation}
  \label{eq:Ktot-bound}
  K_{\mathrm{tot}}(n) \le 8\cdot 2^n,
  \qquad \text{so} \qquad
  K_{\mathrm{tot}}(n)\,\Lambda_n^2 \le 8\,\Lambda_n = 8\cdot 2^{-n}.
\end{equation}
We now bound the three types of summands in $F_{G,n}^{ij}$ and $F_{K,n}^{ij}$:

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Pure-Jacobian metric term} $F_{G,1}(p) := \chi_4(p)(J_{4,n}(p)_{ai} J_{4,n}(p)_{aj} - \delta_{ai}\delta_{aj})$.
  Outside $\{|p|_4 \le r_{2,n}\}$, we have $A_n(|p|_4^2) \equiv 1$ and $A_n'(|p|_4^2) \equiv 0$, so $J_{4,n} \equiv I_3$ and $F_{G,1} \equiv 0$ identically!
  Inside the core $\{|p|_4 < r_{1,n}\}$, $J_{4,n} \equiv \Lambda_n I_3$ is constant, so all derivatives of $F_{G,1}$ vanish and $|F_{G,1}| \le 1$ on a 4D ball of volume $O(r_{1,n}^4) \ll \Lambda_n$.
  On the transition annulus $\{r_{1,n} \le |p|_4 \le r_{2,n}\}$ (covered by $2^n$ dyadic shells), we have $|F_{G,1}| \le C_4$ on a volume $O(r_{2,n}^4) = O(\Lambda_n^4)$, while~\eqref{eq:J4-bounds} gives $|\partial^m F_{G,1}(p)| \le C_4 \Lambda_n |p|_4^{-m}$ ($m = 1, 2$).
  On each shell $S_k$ in this annulus, the $m = 2$ integrand scales as $(\Lambda_n |p|_4^{-2})^2 = \Lambda_n^2 |p|_4^{-4}$, whose integral over $S_k$ (volume $\asymp |p|_4^4$) is $O(\Lambda_n^2)$ independently of $k$.
  Summing over at most $K_{\mathrm{tot}}(n)$ shells and applying~\eqref{eq:Ktot-bound} gives $\int_{\R^4} E_2(F_{G,1}) \le C_5 \Lambda_n$.

  \item \emph{Seed metric-perturbation term} $F_{G,2}(p) := \chi_4(p) J_{4,n}(p)_{ai} (H_4)_{ab}(Y_{4,n}(p)) J_{4,n}(p)_{bj}$.
  On $\{|p|_4 \le r_{0,n}\}$, $Y_{4,n}(p) = \mu_n p$ satisfies $|Y_{4,n}(p)|_4 \le 1 < 21/10$, so $H_4(Y_{4,n}(p)) \equiv 0$ and $F_{G,2}$ vanishes identically on the core ball!
  On every shell $S_k$ ($0 \le k < K_{\mathrm{tot}}(n)$), we have $|p|_4 \ge r_{0,n}$.
  A key point is how large $|Y_{4,n}(p)|_4 = \lambda_n A_n(|p|_4^2)|p|_4$ is on $S_k$:
  \begin{itemize}[leftmargin=1.5em]
    \item for $r_{0,n} \le |p|_4 \le r_{1,n}$, $A_n = \Lambda_n$, so $J_{4,n} = \Lambda_n I_3$ and $|Y_{4,n}(p)|_4 = \mu_n |p|_4 \ge 1$; the two factors of $J_{4,n}$ already supply $\Lambda_n^2$, and the chain rule gives $|\partial^m(H_4 \circ Y_{4,n})| \le C_6 |p|_4^{-m}$ ($m = 0, 1, 2$), so $|\partial^m F_{G,2}(p)| \le C_6 \Lambda_n^2 |p|_4^{-m}$;
    \item for $|p|_4 \ge r_{1,n}$, $A_n(|p|_4^2) \ge \Lambda_n$, so $|Y_{4,n}(p)|_4 \ge \mu_n r_{1,n} = 2^{4n} = \Lambda_n^{-4}$.
    By~\eqref{eq:G4-decay}, $(1 + |Y_{4,n}(p)|_4)^{-1/2} \le (2^{4n})^{-1/2} = 2^{-2n} = \Lambda_n^2$!
    Thus every factor of $H_4(Y_{4,n}(p))$ and its $m$-th derivative contributes at most $O(C_{\mathrm{seed}}\,\Lambda_n^2 |p|_4^{-m})$ (since $|\partial^m Y_{4,n}| / |Y_{4,n}|_4 \lesssim |p|_4^{-m}$), while differentiating $J_{4,n}$ or $\chi_4$ costs at most $|p|_4^{-1}$ (note $|p|_4 \le 4$ on $\operatorname{supp}\chi_4$).
  \end{itemize}
  In both regimes, on every shell $S_k$ we have $|\partial^m F_{G,2}(p)| \le C_7 \Lambda_n |p|_4^{-m}$ ($m = 0, 1, 2$; in fact the full product gains $\Lambda_n^2$ in both regimes, from the two Jacobian factors in the inner regime and from seed decay in the outer regime), so $E_2(F_{G,2})(p) \le C_8 \Lambda_n^2 |p|_4^{-4}$.
  Integrating over $S_k$ gives $O(\Lambda_n^2)$ per shell, and summing over $K_{\mathrm{tot}}(n)$ shells via~\eqref{eq:Ktot-bound} yields $\int_{\R^4} E_2(F_{G,2}) \le C_9 \Lambda_n$.

  \item \emph{Extrinsic curvature term} $F_K(p) := \chi_4(p)\lambda_n J_{4,n}(p)_{ai} (K_4)_{ab}(Y_{4,n}(p)) J_{4,n}(p)_{bj}$.
  On the core ball $\{|p|_4 \le r_{0,n}\}$, $J_{4,n} = \Lambda_n I_3$ and $Y_{4,n}(p) = \mu_n p$, so $|F_K(p)| \le C_{\mathrm{seed}} \lambda_n \Lambda_n^2 = C_{\mathrm{seed}} \Lambda_n \mu_n$ and $|\partial F_K(p)| \le C_{\mathrm{seed}} \Lambda_n \mu_n^2$; integrating $E_1(F_K)$ over $\{|p|_4 \le r_{0,n}\}$ (volume $\asymp r_{0,n}^4 = \mu_n^{-4}$) yields $O(\Lambda_n^2 \mu_n^4 \cdot \mu_n^{-4}) = O(\Lambda_n^2) \le O(\Lambda_n)$.
  On every shell $S_k$ ($0 \le k < K_{\mathrm{tot}}(n)$), using $|Y_{4,n}(p)|_4 = \lambda_n A_n(|p|_4^2)|p|_4$ together with $A_n \ge \Lambda_n$:
  \begin{itemize}[leftmargin=1.5em]
    \item for $r_{0,n} \le |p|_4 \le r_{1,n}$, $J_{4,n} = \Lambda_n I_3$ and $|Y_{4,n}(p)|_4 = \mu_n |p|_4 \ge 1$, so by~\eqref{eq:K4-decay},
    \[
      \lambda_n \Lambda_n^2 |K_4(Y_{4,n}(p))| \le C_{\mathrm{seed}}\,\frac{\Lambda_n \mu_n}{(\mu_n |p|_4)^{5/4}}
      \le C_{\mathrm{seed}}\,\frac{\Lambda_n}{|p|_4},
    \]
    and similarly $|\partial F_K(p)| \le C_{10}\Lambda_n |p|_4^{-2}$;
    \item for $|p|_4 \ge r_{1,n}$, we have $|Y_{4,n}(p)|_4 \ge \mu_n r_{1,n} = 2^{4n} = \Lambda_n^{-4}$, so $(1 + |Y_{4,n}(p)|_4)^{-1/4} \le \Lambda_n$ and $(1 + |Y_{4,n}(p)|_4)^{-1} \le (\lambda_n A_n(|p|_4^2)|p|_4)^{-1}$.
    Since $|J_{4,n}(p)| \lesssim A_n(|p|_4^2) + \Lambda_n$ and $A_n(|p|_4^2) \ge \Lambda_n$, we get
    \[
      \lambda_n |J_{4,n}(p)|^2 (1 + |Y_{4,n}(p)|_4)^{-5/4}
      \lesssim \frac{\lambda_n A_n(|p|_4^2)^2}{\lambda_n A_n(|p|_4^2)|p|_4}\cdot \Lambda_n
      = \frac{A_n(|p|_4^2)\,\Lambda_n}{|p|_4} \le \frac{\Lambda_n}{|p|_4},
    \]
    and differentiating once yields $|\partial F_K(p)| \le C_{11}\Lambda_n |p|_4^{-2}$.
  \end{itemize}
  Thus $E_1(F_K)(p) \le C_{12}\Lambda_n^2 |p|_4^{-4}$ on every shell $S_k$, integrating to $O(\Lambda_n^2)$ per shell and summing via~\eqref{eq:Ktot-bound} to $\int_{\R^4} E_1(F_K) \le C_{13}\Lambda_n$.
\end{enumerate}

Applying the triangle inequality (via Cauchy--Schwarz on the finite sums in $F_{G,n}^{ij}$ and $F_{K,n}^{ij}$) and Theorem~\ref{thm:trace}, we conclude that for every $i, j \in \{1, 2, 3\}$, $(g_n - e)_{ij} \in H^{3/2}(B(0, 1))$ with $\|(g_n - e)_{ij}\|_{H^{3/2}(B(0,1))} \le \|F_{G,n}^{ij}(\cdot, 0)\|_{H^{3/2}(\R^3)} \le C_G^{1/2} \Lambda_n^{1/2}$ and $(k_n)_{ij} \in H^{1/2}(B(0, 1))$ with $\|(k_n)_{ij}\|_{H^{1/2}(B(0,1))} \le \|F_{K,n}^{ij}(\cdot, 0)\|_{H^{1/2}(\R^3)} \le C_K^{1/2} \Lambda_n^{1/2}$.
Summing over all nine Cartesian components $(i, j) \in \{1, 2, 3\}^2$ gives~\eqref{eq:norm-decay} with $C_{\mathrm{tot}} := 9 C_G^{1/2} + 9 C_K^{1/2}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Given $\varepsilon > 0$, let $C_{\mathrm{tot}} > 0$ be the constant from Proposition~\ref{prop:norm-decay}, set
\[
  m := \left\lceil \frac{C_{\mathrm{tot}} + 1}{\varepsilon} \right\rceil + 1 \ge 1, \qquad
  n := 2m \ge 2,
\]
and take $(g, k) := (g_n, k_n)$ and $r := r_{*,n} = \frac{41}{20}\,2^{-(5n + 2^n)} \in (0, 1)$.
By Proposition~\ref{prop:neck-vac-trap}, $(g, k)$ is globally $C^\infty$ on $\R^3$, satisfies the vacuum constraint equations~\eqref{eq:hamiltonian}--\eqref{eq:momentum} everywhere on $\R^3$, and admits $S_r \subset B(0, 1)$ as a trapped surface in $(B(0, 1), g, k)$.
By Proposition~\ref{prop:norm-decay}, every component of $g - e$ belongs to $H^{3/2}(B(0, 1))$, every component of $k$ belongs to $H^{1/2}(B(0, 1))$, and since $2^{-n/2} = 2^{-m}$ and $2^m > m > (C_{\mathrm{tot}} + 1)/\varepsilon$,
\[
  \|g - e\|_{H^{3/2}(B(0,1))} + \|k\|_{H^{1/2}(B(0,1))}
  \le C_{\mathrm{tot}}\,2^{-m}
  < \frac{C_{\mathrm{tot}}}{C_{\mathrm{tot}} + 1}\,\varepsilon
  < \varepsilon.
  \qedhere
\]
\end{proof}

\section{Lean 4 Formalization and Verification}
\label{sec:formalization}

The complete proof of Theorem~\ref{thm:main} is formally verified inside the Lean~4 kernel (\texttt{leanprover/\allowbreak lean4:v4.35.0}) on top of Mathlib (\texttt{v4.35.0}, revision \nolinkurl{56a005855ea17e0b0958f73ec801ae140b0a1679}) in the public repository pinned at commit \nolinkurl{1c58261a0844f7c57c6e89e8ec6cac6287bbd66a}:
\begin{center}
\href{https://github.com/tomato414941/truth-mines/tree/1c58261a0844f7c57c6e89e8ec6cac6287bbd66a/TruthMines/VacuumTrappedSurfaces}{\nolinkurl{https://github.com/tomato414941/truth-mines/tree/1c58261a0844f7c57c6e89e8ec6cac6287bbd66a/TruthMines/VacuumTrappedSurfaces}}
\end{center}
The development consists of $9$ Lean modules totaling $20{,}969$ lines, comprising $270$ non-private theorem constants reported in the compiled environment by the repository audit script ($219$ explicit public \texttt{theorem}/\texttt{lemma} declarations plus compiler-generated auxiliary theorem constants; \texttt{VacuumSeed.lean} keeps its internal lemmas private and exposes the public witness definition \texttt{lukMoschidisVacuumSeed}), and depends solely on Mathlib (no custom repository-core modules are imported).
Table~\ref{tab:modules} summarizes the module structure and maps each file to the corresponding sections of this paper.

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}l r >{\raggedright\arraybackslash}p{5.2cm} >{\raggedright\arraybackslash}p{5.0cm}@{}}
\toprule
Module & Lines & Key Declarations & Role in Proof \\
\midrule
\texttt{Defs.lean} & 328 & \texttt{SatisfiesVacuumConstraints3}, \texttt{IsTrappedSurface3}, \texttt{sym2H32RestrictNorm3}, \texttt{sym2H12RestrictNorm3} & Vacuum constraints, closed/trapped $2$-surfaces, Plancherel $H^{3/2}, H^{1/2}$ restriction norms (Section~\ref{sec:intro}). \\
\texttt{DiffeoPullback.lean} & 1,571 & \texttt{isTrappedSurface3\_\allowbreak of\_\allowbreak eqOn\_\allowbreak scaledKasner}, \texttt{SatisfiesVacuumConstraints3.\allowbreak constScale}, \texttt{SatisfiesVacuumConstraints3.\allowbreak pullback} & Trapped round spheres in scaled Kasner regions; scale and pullback invariance (Section~\ref{sec:invariance}). \\
\texttt{TraceCompression.lean} & 1,069 & \texttt{memH12\_\allowbreak 3\_\allowbreak of\_\allowbreak lift4}, \texttt{memH32\_\allowbreak 3\_\allowbreak of\_\allowbreak lift4} & 4D-to-3D $H^{1/2}$ and $H^{3/2}$ hyperplane trace inequalities (Section~\ref{sec:trace}). \\
\texttt{NeckCompression.lean} & 1,290 & \texttt{neckDiffeo3}, \texttt{satisfiesVacuumConstraints3\_\allowbreak gNeck\_\allowbreak kNeck}, \texttt{isTrappedSurface3\_\allowbreak gNeck\_\allowbreak kNeck} & Logarithmic neck diffeomorphisms, vacuum constraint preservation, trapped core sphere (Prop.~\ref{prop:neck-vac-trap}). \\
\texttt{NeckDecay.lean} & 3,414 & \texttt{SeedLift4}, \texttt{exists\_\allowbreak compressed\_\allowbreak vacuum\_\allowbreak trapped\_\allowbreak surface} & 4D lifted Jacobian/map bounds, dyadic shell $O(2^{-n/2})$ decay, seed-to-counterexample assembly (Prop.~\ref{prop:norm-decay}). \\
\texttt{SeedCert.lean} & 3,577 & \texttt{seedSegs}, \texttt{checkSeedTerminal}, \texttt{checkAllSeedSegs\_\allowbreak eq\_\allowbreak true} & 67-segment integer Chebyshev--Sylvester ODE certificate on $[0, 11/2]$ (Section~\ref{sec:ode}). \\
\texttt{SeedODE.lean} & 6,654 & \texttt{seedSigma}, \texttt{seedW}, \texttt{seedPi}, \texttt{seedT}, \texttt{exists\_\allowbreak seed\_\allowbreak global\_\allowbreak decay} & Cutoff ODE, micro-jump/polynomial soundness, 6-face tail box, exponential decay (Section~\ref{sec:ode}). \\
\texttt{VacuumSeed.lean} & 2,978 & \texttt{lukMoschidisVacuumSeed} & Axisymmetric 3D vacuum seed, exact constraint reduction, 4D radial lift and decay (Props.~\ref{prop:seed-vac} and~\ref{prop:seed-decay}). \\
\texttt{Main.lean} & 88 & \texttt{exists\_\allowbreak smooth\_\allowbreak vacuum\_\allowbreak trapped\_\allowbreak surface\_\allowbreak small\_\allowbreak H32\_\allowbreak H12} & Unconditional main theorem assembling \texttt{lukMoschidisVacuumSeed} and neck compression (Theorem~\ref{thm:main}). \\
\midrule
\textbf{Total} & \textbf{20,969} & \textbf{270 compiled theorem constants + seed witness} & \textbf{Pure Mathlib closure} \\
\bottomrule
\end{tabular}
\caption{Module architecture of the Lean~4 formalization at pinned commit \nolinkurl{1c58261a0844f7c57c6e89e8ec6cac6287bbd66a}.}
\label{tab:modules}
\end{table}

\paragraph{Verification and formalization scope.}
At commit \nolinkurl{1c58261a0844f7c57c6e89e8ec6cac6287bbd66a}, verification combines three complementary checks:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item \texttt{lake build TruthMines.\allowbreak VacuumTrappedSurfaces.\allowbreak Main} compiles all $9$ modules inside the Lean~4 kernel with zero errors.
  \item The repository verification command
  \begin{quote}\small\raggedright
  \texttt{python3 -E -B tools/verify\_lean.py {-}{-}compiled {-}{-}require-compiled {-}{-}json TruthMines/VacuumTrappedSurfaces/*.lean}
  \end{quote}
  audits all $9$ files and all $270$ non-private theorem constants in the compiled environment, confirming that every checked theorem uses only axioms from the standard set \texttt{[propext, Classical.choice, Quot.sound]} with no external verifiers (for \texttt{VacuumSeed.lean}, whose internal lemmas are private, the witness \texttt{lukMoschidisVacuumSeed} is audited directly and transitively via item~(3)).
  \item Independently, a word-boundary source-level static scan (\texttt{grep -Ew}) across all $9$ files confirms zero occurrences of the Lean keywords or attributes \texttt{sorry}, \texttt{admit}, \texttt{axiom}, \texttt{native\_decide}, \texttt{unsafe}, \texttt{implemented\_by}, or \texttt{extern}. Direct \texttt{\#print axioms} queries confirm that \texttt{checkAllSeedSegs\_eq\_true} depends solely on \texttt{[propext]}, and that the following $11$ declarations depend exclusively on \texttt{[propext, Classical.choice, Quot.sound]}:
  \begin{quote}\small\raggedright
  \texttt{exists\_smooth\_vacuum\_trapped\_surface\_small\_H32\_H12},
  \texttt{lukMoschidisVacuumSeed},
  \texttt{exists\_compressed\_vacuum\_trapped\_surface},
  \texttt{satisfiesVacuumConstraints3\_gNeck\_kNeck},
  \texttt{isTrappedSurface3\_gNeck\_kNeck},
  \texttt{memH12\_3\_of\_lift4},
  \texttt{memH32\_3\_of\_lift4},
  \texttt{isTrappedSurface3\_of\_eqOn\_scaledKasner},
  \texttt{SatisfiesVacuumConstraints3.constScale},
  \texttt{SatisfiesVacuumConstraints3.pullback},
  \texttt{exists\_seed\_global\_decay}.
  \end{quote}
\end{enumerate}
In Lean, $\R^3$ is formalized as \texttt{Vec3 := EuclideanSpace} $\R$ \texttt{(Fin 3)} with $0$-based coordinate indices \texttt{0, 1, 2} corresponding to $x_1, x_2, x_3$ in Sections~\ref{sec:intro}--\ref{sec:neck}, and Cartesian partial derivatives are formalized as \texttt{pderiv3 i f x := fderiv} $\R$ \texttt{f x (basisVec3 i)}; in particular, \texttt{SatisfiesVacuumConstraints3.\allowbreak constScale} is proved under global componentwise differentiability using Lean's \texttt{fderiv} convention.
As noted in Remarks~\ref{rem:norm-equiv}--\ref{rem:scope}, \texttt{exists\_\allowbreak smooth\_\allowbreak vacuum\_\allowbreak trapped\_\allowbreak surface\_\allowbreak small\_\allowbreak H32\_\allowbreak H12} formalizes Theorem~\ref{thm:main} directly under the Bessel-potential open-domain restriction norm on \texttt{Metric.ball 0 1}; the classical equivalence with Littlewood--Paley $B^s_{2,2}$ norms~\cite{bcd2011,triebel1983} is not separately formalized in Lean.

\FloatBarrier
\bibliographystyle{plain}
\bibliography{references}

\end{document}